\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}

\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\rad}{\operatorname{rad}}

\newcommand{\soc}{\operatorname{soc}}
\newcommand{\F}{\mathbb F}

\newcommand{\AAref}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\author{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\urladdr{\href{https://orcid.org/0000-0001-5736-6634}{ORCID 0000-0001-5736-6634}}
\date{2 January 2027}
\title[Representation type and unary pp formulas]{Representation type and the universal theory of unary pp formulas}
\hypersetup{pdftitle={Representation type and the universal theory of unary pp formulas},pdfauthor={Santiago Pineda Montoya}}
\thanks{Preprint, version 1.0. \href{https://doi.org/10.5281/zenodo.25910245}{doi:10.5281/zenodo.25910245}. \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.}
\begin{document}
\begin{abstract}
For a finite-dimensional algebra of infinite representation type, we realize subspace lattices of every finite rank in the lattice of positive primitive formulas in one free variable. The underlying indecomposable witness for rank \(m\) has dimension at most a constant times \(m\). The witnesses can be chosen with uniformly bounded endomorphism radical length over any field. A rank-\(m\) geometry has optimal realization cost of order \(m^2\) in total variables and in scalar equations. In infinite type the universal theory in the language of meet and join determines and is determined by the characteristic. Identities are decidable and the universal Horn theory is undecidable. We compute the exact distributivity index in every arity. Over finite or algebraically closed fields the complete order theory is decidable exactly in finite type. An ultrapower converts infinitely many isomorphism classes in a fixed dimension over the separable closure into a module over \(k(t)\) whose two independent generic specializations are nonisomorphic. We characterize this fixed-dimension condition by free modules over truncated polynomial rings at several scales and, over infinite fields, by lifting one self-extension together with endomorphisms. An incidence argument gives the step directly for infinite-type radical-square-zero quotients. For the general case we invoke the separably closed field case of Tang's finite-length criterion, currently a preprint. A second ultraproduct argument makes the growth and nilpotence bounds uniform in the dimension of the algebra. An eight-element commutative ring gives the smallest separation from decidability of the common module theory.
\end{abstract}
\maketitle
\tableofcontents\enlargethispage{3pt}

A positive primitive (pp) formula is an existentially quantified finite conjunction of homogeneous linear equations. We take one free module variable, identify formulas equivalent in every module and order the resulting classes by implication. Quantification in the resulting lattice ranges over these classes. This differs from quantification over elements of modules, even when both decision problems use the same finite ring. The distinction is visible already for the Kronecker quiver. It also explains why this classification does not settle conjectures concerning decidability of the common module theory of tame algebras.

The passage to one free variable is local to an indecomposable module. A large irredundant tuple first appears in a fixed power of that module. The generator bound for projections and kernels forces a large submodule layer in a single copy. Section~\ref{sec:bongartz} gives a short argument based on Bongartz's finite-dimensional embedding. Enomoto's nilpotence estimate yields the separate Proposition~\ref{prop:enomoto}. Section~\ref{sec:moving} derives movement from a fixed-dimensional family by an ultrapower and then truncates the resulting module. The fixed-dimensional family is supplied by Bongartz when the algebra splits over the separable closure and in general by the field case of Tang's Theorem~1.4 \cite{Tang}, a recent preprint. We also give a criterion by finite truncations (Theorem~\ref{thm:jets}), a criterion using one self-extension (Theorem~\ref{thm:arc}), a test using all ranks of the extension action (Proposition~\ref{prop:inc}) and direct proofs for infinite-type radical-square-zero and hereditary quotients (Corollary~\ref{cor:rsz} and Proposition~\ref{prop:hered}). These arguments are independent of that criterion of Tang. The moving-module method and the finite-type bound have antecedents in \cite[Sections~2, 3 and~10]{Hexagon}. We include proofs of all steps used from those sections. Section~\ref{sec:uniform} proves uniform bounds for the modules, their endomorphism radicals and the formula sizes. Section~\ref{sec:frame} specifies the logical fragment of the classical group reduction.

\section{One free variable and representation type}\label{sec:finite-type}

Let \(k\) be a field and \(A\) a nonzero associative unital
finite-dimensional \(k\)-algebra. We use unital left modules and write
\(A\text{-}\mathrm{mod}\) for the finite-dimensional ones. Here a
\emph{finite} module means finite-dimensional over the indicated field.
Finite representation type means that there are only finitely many
isomorphism classes of finite indecomposables. For right modules one
replaces \(A\) by its opposite. For a field extension \(L/k\), subscripts
\(L\) denote scalar extension. Write \(\rad\) for the Jacobson radical.
An algebra is \emph{split} if its quotient by its radical is a product
of full matrix algebras over its ground field.

Write \(L_A=\mathrm{pp}^1_A\) for the lattice defined above and
\(\mathcal L_k(m)=\operatorname{Sub}_k(k^m)\) for the subspaces of
\(k^m\) under inclusion. We use the lattice signature
\(\{\wedge,\vee\}\) without designated bounds. In particular an interval
is a sublattice in this signature. A universal sentence is the universal
closure of a quantifier-free formula. A universal Horn sentence is a
conjunction of universally closed implications from finite conjunctions
of equations to an equation or to falsity. For \(h\ge1\), call a lattice
\(h\)-distributive if it satisfies the identity
\[
 x\wedge\bigvee_{i=0}^h y_i
 =
 \bigvee_{i=0}^h\left(x\wedge\bigvee_{\substack{0\leq j\leq h\\ j\ne i}}y_j\right).
\tag{\(\mathrm D_h\)}
\]

\begin{theorem}\label{thm:finite-type}
Let \(k\) be any field.
\begin{enumerate}
\item If \(A\) has infinite representation type, \(L_A\) contains a
sublattice isomorphic to \(\mathcal L_k(m)\) for every \(m\geq 1\).
Its universal theory is exactly the common universal theory of these
finite-dimensional subspace lattices. It has decidable identities and
undecidable universal Horn theory.
\item \(A\) has finite representation type if and only if \(L_A\) is
\(h\)-distributive for some positive integer \(h\).
\item If \(k\) is finite or algebraically closed, the first-order
theory of the pure order \((L_A,\leq)\) is decidable if and only if \(A\)
has finite representation type. This is a statement for each fixed
algebra.
\end{enumerate}
\end{theorem}

The arity in this statement is significant. Under the hypotheses of
\href{https://doi.org/10.1112/jlms/jdw055}{Gregory and Prest,
Theorem~2.1} \cite{GP}, a bimodule giving a representation embedding induces
a lattice embedding from one-variable formulas for the source
into \(a\)-variable formulas for the target, where \(a\) is the size
of a generating tuple for the bimodule on the right. Here the
target has arity one throughout, independently of the embedding.

\subsection{From endomorphism layers to intervals}

Write \(U\) for the underlying vector space functor on finite-dimensional
\(A\)-modules. We use the identification of \(L_A\) with the lattice of
finitely generated subfunctors of \(U\) \cite[Chapters~8 and~12]{Prest}.
A pointed module \((M,x)\), where \(x\in M\), generates the image
of evaluation at \(x\) from \(\Hom_A(M,-)\) to \(U\). Finitely many
such generators combine into a single point on their direct sum.
A finite presentation of \(M\) expresses this image by a pp formula.
Conversely, take the variables of a pp formula as generators and its
equations as relations, marking the generator for its free variable.
The resulting pair is a \emph{free realization} of the formula, meaning
that its solutions on any module are precisely the images of the mark.
In particular implication into a second formula is equivalent to the
second formula holding at this mark, by preservation under homomorphisms.
Thus testing on finite modules suffices even for equivalence on all
modules. Evaluation preserves meet and join, given by intersection and
sum.

For an indecomposable finite-dimensional module \(M\) put
\[
 E=\operatorname{End}_A(M),\qquad J=\operatorname{rad}E,\qquad D=E/J .
\]
Fitting's lemma makes \(E\) local, so \(D\) is a division algebra.
We let \(E\) act on \(M\) on the left by evaluation.

\begin{lemma}\label{lem:endo-layer-interval}
If \(Y\subseteq M\) is an \(E\)-submodule and
\(\dim_D(Y/JY)\geq r\), then \(L_A\) contains an interval isomorphic
to the lattice of left \(D\)-subspaces of \(D^r\). In particular it
contains \(\mathcal L_k(r)\) as a sublattice.
\end{lemma}

\begin{proof}
Choose \(y_1,\ldots,y_r\) in \(Y\) independent modulo \(JY\) over
\(D\). Let \(P=\operatorname{Hom}_A(M,-)\), and write \(P'\) for the
subfunctor of nonsections, where a section means a map with a left
inverse. Locality of \(E\) makes this a subfunctor. Indeed, if a sum
of two nonsections had a left inverse, the identity of \(M\) would be
a sum of two nonunits in \(E\). A section generates \(P\), so \(P'\)
is its unique maximal subfunctor. Denote the simple quotient by \(S\).

The subfunctor \(P'\) is finitely generated. For noninjective \(M\)
this follows from a left almost split map \(M\to B\) in finite-dimensional
modules \cite[Chapter~V]{ARS}. By definition this map is a
nonsection through which every nonsection out of \(M\) factors.
Thus \(P'\) is the image of \(\operatorname{Hom}_A(B,-)\to P\).
For injective \(M\) use \(M\to M/\operatorname{soc}M\).
Indeed the socle of an indecomposable injective is simple and essential,
and every monomorphism from \(M\) splits.

Let \(T\) be the image of the map \(P^r\to U\) which sends
\((f_i)\) to \(\sum_i f_i(y_i)\), and let \(T'\) be the image of
\((P')^r\). The kernel of the evaluation map on \(P^r\) lies in \((P')^r\). Otherwise
composition with a left inverse of some \(f_j\) would give an
\(E\)-linear relation on the \(y_i\) with coefficient \(1\) at \(j\),
contradicting independence modulo \(JY\). Hence \(T/T'\simeq S^r\).
The functor \(S\) vanishes on every indecomposable other than \(M\),
up to isomorphism, and \(S(M)={}_D D\). By additivity and the matrix
description of maps between sums, evaluation at \(M\) identifies the
subobjects of \(S^r\) with left \(D\)-subspaces of \(D^r\).
Every such subobject has a finite generating set. Its preimage in
\(T\) is generated by lifts together with generators of \(T'\).
This realizes the entire interval \([T',T]\) in \(L_A\).
Since \(k\) is central in \(D\), extension of scalars
\(V\mapsto D\otimes_k V\) preserves sums, intersections and strict
inclusions, giving the asserted sublattice.
\end{proof}

A large composition length over \(E\) alone would not suffice for
this argument. For example, the Kronecker representation with arrows
\(I_n\) and one nilpotent Jordan block has endomorphism ring
\(k[t]/(t^n)\). Its underlying space is free of rank two over this
ring and has endolength \(2n\), yet each radical layer has dimension
two. In fact every submodule of that free module is generated by at
most two elements, by projecting onto one coordinate and then taking
the kernel.

\begin{proposition}\label{prop:exact-h}
Over any field, the least \(h\geq1\) for which \(L_A\) satisfies
\(\mathrm D_h\) is precisely
\[
 \sup_{M}\ \max_{Y\subseteq M\ \text{an } E\text{-submodule}}
       \dim_D(Y/JY),
\]
where \(M\) runs over the finite-dimensional indecomposables and
\(E,J,D\) depend on \(M\) as above. We take the least \(h\) to be
infinite if no such identity holds.
\end{proposition}

\begin{proof}
If the supremum exceeds \(h\), Lemma~\ref{lem:endo-layer-interval}
gives a copy of \(\mathcal L_k(h+1)\). Its coordinate lines \(y_i\)
and the line \(x\) spanned by the all-ones vector violate
\(\mathrm D_h\). Conversely, suppose the supremum is at most \(h\).
At each \(M\), the \(y_i(M)\) are \(E\)-submodules. Put
\(Y=\sum_i y_i(M)\). A basis for \(Y/JY\) can be chosen from the
union of their images, so at most \(h\) of them span modulo \(JY\).
Nakayama's lemma shows that those same submodules sum to \(Y\).
This gives the identity on evaluation at every \(M\), with the
omitted index allowed to depend on \(M\). These evaluations jointly
reflect equality by additivity.
\end{proof}

\section{A short proof by reflection of sections}\label{sec:bongartz}

For a finite indecomposable \(M\), write
\[
 w(M)=\max_{Y\le {}_E M}\dim_D(Y/JY),\qquad h(A)=\sup_M w(M).
\]
Here \(E=\End_A M\), \(J=\rad E\) and \(D=E/J\). A tuple is
\emph{irredundant} if no entry lies in the submodule generated by the
others. Over a finite-dimensional local algebra this is equivalent to
its images forming a basis of the submodule it generates modulo the
radical times that submodule, by Nakayama's lemma. In particular
\(w(M)\) bounds the size of every irredundant tuple in \(M\).
Any \(E\)-submodule of \(M^s\) has at most \(s w(M)\) generators.
Project to the first coordinate, lift generators of the image, and apply
induction to the kernel. The direct sum of \(s\) copies of a maximizing
\(Y\) attains the bound. The proofs of Lemma~\ref{lem:endo-layer-interval}
and Proposition~\ref{prop:exact-h} apply to \(U^s\), evaluating each
map on a marked \(s\)-tuple coordinate by coordinate. Thus the exact
distributivity index in arity \(s\) is \(s h(A)\). In particular,
an irredundant tuple of length \(n\) in \(M^s\) forces a submodule
of one copy of \(M\) with top dimension at least \(\lceil n/s\rceil\).

\begin{proposition}\label{prop:bong}
Let \(\mathcal D\) be the full category of finite Kronecker representations
\((V,W;a,b:V\to W)\) over \(k\) with \(\ker a\cap\ker b=0\), equipped with the exact sequences inherited from representations. Suppose there is a \(k\)-linear exact functor
\(F:\mathcal D\to A\text{-}\mathrm{mod}\) preserving indecomposables and reflecting their isomorphism classes. Set \(S=(0,k)\), \(s=\dim_k F(S)\). For
\[
 T_n=(k^n,k^{n+1};a,b),\qquad a e_i=f_i,\quad b e_i=f_{i+1},\quad n\ge1,
\]
we have \(s w(F(T_n))\ge n+1\) and \(\dim_k F(T_n)\le n\dim_k F(T_1)\).
\end{proposition}
\begin{proof}
The two shift relations force each column of the source endomorphism matrix to be the previous column shifted down one step, with zero first entry and zero last entry in the preceding column. Thus \(\End(T_n)=k\), since the images also span the target. Write \(f_i:S\to T_n\) for the corresponding sink maps and \(M=F(T_n)\).

A map \(i:T_n\to B\) in \(\mathcal D\) whose image under \(F\) is a section must itself be a section. Indeed decompose \(B\) into indecomposables. Locality of \(\End(M)\) gives a component of \(F(i)\) that is a section, hence an isomorphism onto that indecomposable summand. Its source and target before applying \(F\) are isomorphic by hypothesis. Composing the component with a chosen identification reduces to a nonzero scalar endomorphism of \(T_n\).

Fix \(j\), and let \(g:S\to T_n^n\) stack the \(f_i\) for \(i\ne j\). Form
\[
 0\longrightarrow S\xrightarrow{(f_j,-g)}
 T_n\oplus T_n^n\longrightarrow B\longrightarrow0 .
\]
The only relation removed is one sink line. For a nonzero source tuple the two arrow images in the direct sum are linearly independent: on any nonzero component they are the coefficient vectors of a nonzero polynomial and its shift. The quotient therefore belongs to \(\mathcal D\). Write \(i:T_n\to B\) for the map of the first summand. If \(F(f_j)=hF(g)\), the row \((1,h)\) on the middle term after applying \(F\) descends to a left inverse of \(F(i)\). Reflection gives a left inverse of \(i\), which would express \(f_j\) as a linear combination of the other \(f_i\), a contradiction. Thus the \(n+1\) maps \(F(f_i)\) are irredundant over \(\End(M)\). Evaluation on a basis of \(F(S)\) embeds their span over this ring into \(M^s\). The bound on generators proves the first assertion.

Let \(u,v:S\to T_1\) be its two sink basis vectors. The exact sequence
\[
 0\to S^{n-1}\xrightarrow{\delta_n}T_1^n\to T_n\to0,
 \qquad (\delta_n)_i=\iota_i v-\iota_{i+1}u
\]
identifies consecutive sink coordinates, where \(\iota_i\) is summand inclusion. Exactness of \(F\) gives the dimension bound.
\end{proof}

\begin{lemma}[Separable descent]\label{lem:descent}
Let \(L/k\) be finite separable of degree \(d\). For each finite indecomposable \(A_L\)-module \(N\), some indecomposable \(A\)-summand \(M\) of its restriction satisfies
\[
 \dim_k M\le d\dim_L N,\qquad w(N)\le d\,w(M).
\]
\end{lemma}
\begin{proof}
The separability idempotent splits \(L\otimes_k\mathrm{Res}\, N\to N\) as an \(A_L\)-map. By Krull--Schmidt, \(N\) is a summand of \(M_L\) for one of the indicated \(M\). An irredundant tuple over \(\End_{A_L} N\) stays irredundant for the action of \(\End_A M\) on \(M_L\). Indeed a redundancy relation would give one on \(N\) by composing each extended coefficient with inclusion and projection. As an \(\End_A M\)-module \(M_L\) is \(M^d\), and the assertion follows.
\end{proof}

\begin{corollary}\label{cor:short}
Suppose \(A\) has infinite representation type and \(A_{k^{\mathrm{sep}}}\) is split, in particular if \(k\) is perfect. For some constant \(C_A\), every \(m\ge1\) has a finite indecomposable witness \(M\) with \(w(M)\ge m\) and \(\dim_k M\le C_A m\).
\end{corollary}
\begin{proof}
Set \(\Omega=k^{\mathrm{sep}}\). The algebra \(A_\Omega\) remains representation-infinite by the descent argument in Proposition~\ref{prop:source} below, which uses only linear algebra and Krull--Schmidt.

Apply Bongartz's representation embedding \cite[Definition~1 and Theorem~6]{Bongartz} over \(\Omega\), using also the split-algebra statement immediately following that theorem. The excluded simple injective summand is exactly what the common-kernel condition rules out. The two objects \(F(S),F(T_1)\) and the two maps \(F(u),F(v)\) in Proposition~\ref{prop:bong} are defined over one finite extension \(L/k\), separable by construction. Taking the displayed cokernels over \(L\) gives models \(N_n\) for all \(F(T_n)\). They are indecomposable since their extensions are. The maps \(F(f_i)\) are induced by the same sink vectors and the cokernel maps, so also descend and remain irredundant: any redundancy would extend to \(\Omega\). Thus \(s w(N_n)\ge n+1\). Apply Lemma~\ref{lem:descent} and take \(n=sdm\).
\end{proof}

The same argument works whenever the embedding of Proposition~\ref{prop:bong} exists over a fixed finite separable extension. Example~\ref{ex:loss} explains the limitation on descent. In the next proposition \(\Omega\) denotes the algebraic closure of a perfect field.

\subsection{The stronger endomorphism estimate and its dependency}
\begin{proposition}\label{prop:enomoto}
For \(k\) perfect and \(A\) representation-infinite there are indecomposables of unbounded dimension whose endomorphism radical has bounded nilpotence index and whose residue division algebra has bounded \(k\)-dimension.
\end{proposition}
\begin{proof}
Here we use Enomoto \cite[Definitions~2.1 and 2.3, Theorem~5.2 and Proposition~5.5]{Enomoto}. Over \(\Omega\) choose the functor in his theorem with retractions on the subcategory where the arrow images also span the sink. This holds for \(T_n\). Since their endomorphisms are scalar, the retraction on \(\End(F(T_n))\) has quotient \(\Omega\) and kernel of \(b\)-th power zero with \(b\le\max(30,4\dim_k A)\); that kernel is the radical. Only exactness on the larger category is needed for the cokernel presentation, which uses \(S\).

Take \(L\) above finite Galois, of degree \(d\). Over \(\Omega\) a restriction of \(N_n\) splits into its \(d\) conjugates. Take a summand \(M\) as in Lemma~\ref{lem:descent}. Then \(M_\Omega\) is a sum of at most \(d\) such conjugates, including \(F(T_n)\). In its endomorphism ring the semisimple quotient is a product of matrix algebras of total dimension at most \(d^2\). A product of \(bd\) radical matrices is a sum over paths of radical blocks. Some summand is visited at least \(b+1\) times, giving a zero product on that path. Endomorphisms commute with scalar extension by their linear equations, and so does the radical here: the radical extends to a nilpotent ideal and the semisimple quotient is separable by perfectness. These bounds thus descend to \(M\). The dimensions grow by Proposition~\ref{prop:bong}. Compare the descent for infinite dimensions in \cite[Theorem~9.1]{Hexagon}.
\end{proof}
Proposition~\ref{prop:enomoto} gives an alternative source of large layers by taking \(Y=J^i M\) and summing their dimensions. The reflection argument gives the generator bound without controlling the radical length. We next give a separate proof covering arbitrary fields.

\section{Linear-size witnesses over arbitrary fields}\label{sec:moving}

\begin{theorem}\label{thm:linear}
Let \(A\) be representation-infinite over any field \(k\). There is a constant \(C_A\) such that for every \(m\ge1\) there exist an indecomposable finite \(A\)-module \(M\) and an \(\End_A(M)\)-submodule \(Y\subseteq M\) satisfying
\[
   \dim_k M\le C_A m,\qquad
   \dim_k(M/Y)\le C_A,\qquad
   \dim_D(Y/JY)\ge m.
\]
Here \(J,D\) refer to \(M\). In particular the \(k\)-dimensions of the residue division rings of the chosen modules are bounded by \(C_A\).
\end{theorem}

\subsection{A fixed dimension and an ultrapower}

For a field extension \(F/k\) call an \(A_F\)-module \emph{constant} if it is isomorphic to \(C_F\) for a finite \(A\)-module \(C\). For a nonempty tuple \(\mathbf t\) of independent variables a finite \(A_{k(\mathbf t)}\)-module \(V\) is \emph{moving} if \(V(\mathbf x)\) and \(V(\mathbf y)\) are nonisomorphic after passing to \(k(\mathbf x,\mathbf y)\) with independent tuples. We follow \cite[Section~2]{Hexagon} in this terminology. Put \(s=k^{\mathrm{sep}}\). Our only representation-theoretic input for the construction will be the condition
\[
 \text{For some \(n\), \(A_s\) has infinitely many isomorphism classes
 of modules of dimension \(n\).} \tag{F}\label{eq:family}
\]
Indecomposability can be required after possibly decreasing \(n\), by Krull--Schmidt. We first prove the equivalence with movement, including descent to the original field. The ultrapower proof replaces the choice of a generic point of a representation scheme in \cite[Proposition~2.3]{Hexagon}.

\begin{lemma}[Specialization]\label{lem:special}
Over a purely transcendental extension in finitely many variables, every finite module is either constant or moving. Movement in several variables implies movement in one variable in the same dimension. A moving module in one variable gives infinitely many pairwise nonisomorphic specializations over every infinite extension of \(k\).
\end{lemma}
\begin{proof}
We give the argument for the specialization facts of \cite[Lemma~2.2]{Hexagon}. If the two generic copies are isomorphic, specialize \(\mathbf y\) in some finite extension \(L/k\), retaining the denominators and a nonzero determinant as rational functions of \(\mathbf x\). Such a point exists in the infinite algebraic closure, by keeping one nonzero coefficient of each relevant polynomial. For the specialized module \(C\) over \(L\), restriction yields
\[
 V(\mathbf x)^{[L:k]}\simeq
      (\mathrm{Res}_{L/k} C)_{k(\mathbf x)} .
\]
Finite indecomposables stay indecomposable under purely transcendental extension. Indeed endomorphisms commute with scalar extension by their linear equations, and any finite division algebra stays division after adjoining central indeterminates and inverting nonzero scalar polynomials. The resulting finite-dimensional domain over the rational function field is a division algebra. Thus the semisimple quotient stays semisimple and the radical extends, by nilpotence. Krull--Schmidt proves constancy. The converse is immediate.

For movement, use the linear system for intertwiners between the two generic copies. Keep a nonzero maximal-rank minor (the empty minor in rank zero) and all denominators. On this locus row reduction gives a basis \(H_j\) of the kernel which stays a basis after specialization, since all larger minors vanish identically. The determinant of \(\sum_j z_jH_j\) is the zero polynomial in independent \(z_j\), as the coefficient field is infinite and there is no invertible intertwiner. This identity persists on the same locus. Replacing \(x_i,y_i\) by \(x^{N^{i-1}},y^{N^{i-1}}\) with \(N\) greater than each individual degree in the finite nonvanishing conditions preserves them by uniqueness of base-\(N\) expansion. This proves the reduction, even for finite \(k\).

In the one-variable case we have a nonzero \(q(x,y)\) such that \(q(a,b)\ne0\) ensures that both specializations exist and are nonisomorphic. Over any infinite extension choose successive values \(a\) avoiding the finitely many with \(q(a,y)=0\) identically and the finitely many roots of \(q(b,y)\) for previously chosen \(b\). This gives the last assertion.
\end{proof}

\begin{proposition}[Ultrapower criterion]\label{prop:ultra}
The following are equivalent.
\begin{enumerate}
\item Condition \eqref{eq:family} holds.
\item For a nonprincipal ultrapower \(F=s^{\mathbb N}/\mathcal U\) there is a finite \(A_F\)-module \(X\) which is not a direct summand of \(C_F\) for any finite \(A\)-module \(C\).
\item There is a moving finite \(A_{k(t)}\)-module.
\end{enumerate}
The implication from (1) to (2) works for every nonprincipal ultrafilter on \(\mathbb N\). If \(k\) is infinite, (1) is also equivalent to infinitely many isomorphism classes in some fixed dimension over \(k\) itself, with the dimension allowed to change.
\end{proposition}
\begin{proof}
Choose pairwise nonisomorphic \(n\)-dimensional modules \(X_i\) as in (1). Take the ultraproduct of their matrices for a fixed basis of \(A\). The action identities give an \(n\)-dimensional \(A_F\)-module \(X\). For each fixed \(C\), the assertion that \(X\) splits off \(C_F\) is a finite system of intertwining equations and the equation for a retraction. By \L o\'s' theorem \cite[Theorem~2.3.2 and Section~2.4.3]{Sch}, a splitting would exist for \(\mathcal U\)-almost all \(X_i\) in \(C_s\). Only finitely many isomorphism classes can occur as summands of \(C_s\). This proves (2). The uniform dimension in (1) is essential to this use of matrices.

Let \(L\subseteq F\) be the field generated over \(k\) by the finitely many action entries of \(X\), with resulting module \(X_L\) over \(L\). In positive characteristic \(p\), every finite tuple of elements of \(k\) independent over \(k^p\) remains independent over \(s^p\) by separability. This is a first-order condition with those parameters, saying that \(\sum a_j z_j^p=0\) forces all \(z_j=0\). It thus persists over \(F^p\) and \(L^p\). Equivalently \(L\otimes_k k^{1/p}\to L^{1/p}\) is injective, by raising a possible relation to the \(p\)-th power. Hence \(L/k\) is separably generated \cite[Tag 030W]{Stacks}. The characteristic-zero case is automatic.

Choose a separating transcendence basis \(\mathbf t\) and put \(K_0=k(\mathbf t)\). The extension \(L/K_0\) is finite separable. Set \(V=\mathrm{Res}_{L/K_0}X_L\). The separability idempotent exhibits \(X_L\) as an \(A_L\)-summand of \(V_L\). If \(V\) were constant, extension to \(F\) would contradict (2). This also excludes an empty transcendence basis. Lemma~\ref{lem:special} gives (3), in dimension \([L:K_0]\dim_F X\). Finally (3) implies (1) by specialization over the infinite field \(s\), and the same argument works over \(k\) when it is infinite. Conversely a fixed-dimensional family over an infinite \(k\) remains pairwise nonisomorphic over \(s\). An invertible matrix in an extended intertwiner space makes the determinant a nonzero polynomial on the original space, so it already has a nonvanishing value over \(k\).
\end{proof}

\begin{proposition}[Source of the fixed dimension]\label{prop:source}
If \(A_s\) is split and \(A\) has infinite type, then \eqref{eq:family} follows from Bongartz. For general \(A\) of infinite type the same conclusion follows from the field case of Tang's finite-length criterion \cite[Theorem~1.4]{Tang}.
\end{proposition}
\begin{proof}
The algebra \(A_s\) has infinite type. Otherwise a finite additive generator would descend to an \(A_L\)-module \(G\) for some finite \(L/k\) inside \(s\). For any finite \(A\)-module \(M\), membership of the identity in the image of the composition map
\[
 \Hom_{A_L}(G,M_L)\otimes_L\Hom_{A_L}(M_L,G)
      \longrightarrow\End_{A_L}(M_L)
\]
can be tested over \(s\) by linear algebra. Hence \(M_L\) is a summand of a finite sum of copies of \(G\). Restriction and a \(k\)-linear functional on \(L\) taking \(1\) to \(1\) put \(M\) in the additive closure of \(\mathrm{Res}_{L/k}G\), a contradiction.

In the split case apply \cite[Theorem~6(i) and the ensuing split-algebra observation]{Bongartz}. The one-dimensional \(s[T]\)-modules with distinct eigenvalues give pairwise nonisomorphic modules of the same dimension by the fixed free rank of the bimodule. In general apply \cite[Theorem~1.4]{Tang} with the central Artinian base equal to \(s\). Finiteness of indecomposable classes in each dimension would give finiteness up to every bounded length over \(s\), forcing finite type.
\end{proof}

This isolates the use of a recent preprint. The separably closed field case of Tang's criterion is also the assertion of \cite[Theorem~A.1]{Hexagon}. We use Tang's statement directly. Neither the stronger abundance assertion nor the endolength estimates are needed here. Conversely, by specialization, an unconditional proof of movement for all infinite-type algebras over infinite fields would itself imply the fixed-dimension assertion of the second Brauer--Thrall problem.

\subsection{Imperfect fields and direct tests for movement}

The split case covers every \(A\) for which \(A/\rad A\) is separable over \(k\). It also covers \(\mathrm{char}\,k=p>\dim_k A\). Indeed over the separably closed field \(s\), any finite division algebra is a purely inseparable extension of \(s\). Its centre is purely inseparable and thus separably closed, and a central division algebra splits over a finite separable extension of its centre \cite[Tags 0752 and 0750]{Stacks}. A proper purely inseparable field extension of \(s\) has degree at least \(p\), whereas the semisimple quotient of \(A_s\) has dimension at most \(\dim_k A\).

\begin{example}[Loss of a moving family under restriction]\label{ex:loss}
Let \(k=\F_p(u,v)\) and \(L=k(u^{1/p},v^{1/p})\), where \(u,v\) are independent. The \(k\)-algebra \(A=L\) has only one finite indecomposable up to isomorphism. Yet
\[
       L\otimes_k L\simeq L[\epsilon,\delta]/(\epsilon^p,\delta^p).
\]
Use the second factor for scalar extension, and take \(\epsilon=\alpha\otimes1-1\otimes\alpha\) and \(\delta=\beta\otimes1-1\otimes\beta\) for \(\alpha=u^{1/p}\), \(\beta=v^{1/p}\). The presentation follows from generation and equality of dimensions. Over \(L(t)\) let \(\epsilon\) act by a nonzero two-by-two square-zero Jordan block \(J_2\) and \(\delta\) by \(tJ_2\). An invertible intertwiner between independent instances would commute with \(J_2\) and force \((x-y)J_2=0\). Thus this family moves. After restriction to \(A_{k(t)}=L(t)\) the module is a vector space of dimension two over that field, hence constant. Infinitely many classes in a fixed dimension over \(\bar k\) would therefore be insufficient in Proposition~\ref{prop:ultra}. Compare \cite[Example~2.7]{Hexagon}.

Here is an explicit change of basis witnessing the collapse. Let \(M_\alpha,M_\beta\)
be their multiplication operators on \(L(t)\) over \(k(t)\). A pair of
actions \(\epsilon=f(t)J_2,\ \delta=g(t)J_2\) gives the two restricted
operators
\[
 \begin{pmatrix}M_\alpha&f(t)I\\0&M_\alpha\end{pmatrix},
 \qquad
 \begin{pmatrix}M_\beta&g(t)I\\0&M_\beta\end{pmatrix}.
\]
Put \(D=f(t)\partial_\alpha+g(t)\partial_\beta\), where these
\(k(t)\)-derivations are well defined because the derivatives of the
defining \(p\)-th powers vanish. Take \(f,g\in k(t)\). Conjugation by
\(\left(\begin{smallmatrix}1&D\\0&1\end{smallmatrix}\right)\)
takes the constant diagonal pair to the displayed pair by
\([D,M_\alpha]=fI\) and \([D,M_\beta]=gI\).
For a nonzero pair the projective ratio \([f:g]\) distinguishes the original
classes over \(L(t)\), since a simultaneous change of basis must respect the
linear relations between the two operators and any nonzero scalar multiple of
\(J_2\) is similar to \(J_2\).
\end{example}

\begin{proposition}[A pencil of extensions]\label{prop:pencil}
Let \(k\) be infinite and let \(X,Y\) be finite semisimple \(A\)-modules. Put \(E=\operatorname{Ext}^1_A(X,Y)\). For \(\xi\in E\) set
\[
 L_\xi:\End_A(X)\oplus\End_A(Y)\to E,\qquad
 (a,b)\longmapsto b_*\xi-a^*\xi .
\]
If the maximum rank of \(L_\xi\) is less than \(\dim_k E\), there is a moving module of dimension \(\dim_k X+\dim_k Y\). In particular this holds for some powers of simple modules \(S,T\) whenever
\[
 e^2\ge4d_Sd_T,\qquad e=\dim_k\operatorname{Ext}^1_A(S,T),
       \qquad d_R=\dim_k\End_A(R).
\]
\end{proposition}
\begin{proof}
Two extensions with the same middle module \(Z\) are in the same orbit under changes of the end terms. Write \(J=\rad A\). Both candidate images of \(Y\) contain \(JZ\) and lie in \(\soc Z\). Choose a complement \(H\) to \(JZ\) in \(\soc Z\). Its injection into \(Z/JZ\) splits there, so \(H\) splits off \(Z\). Each image equals \(JZ\) plus its intersection with \(H\), and these intersections are isomorphic by semisimple cancellation. An automorphism of \(H\) matching them extends to \(Z\) by the identity on a complement containing \(JZ\). This proves the orbit assertion. It persists over purely transcendental extensions by the radical argument of Lemma~\ref{lem:special}. The spaces of endomorphisms and extensions commute with field extension by applying Hom to finite projectives through the first two syzygies.

Take a maximum-rank point \(\xi\) and \(\eta\notin\operatorname{im} L_\xi\). The class \(v_t=\xi+t\eta\) gives a family, for instance by taking the corresponding combination of maps from the first syzygy of \(X\) to \(Y\) and forming the pushout. If the two generic middle terms were isomorphic, the orbit assertion would give invertible \(a,b\) over \(k(x,y)\) with
\[
                     v_x=b_*v_y\,a^{-1}
\]
using right multiplication for pullback. Differentiation with respect to \(x\), holding \(y\) fixed, gives
\(\eta=(b'b^{-1})_*v_x-v_x(a'a^{-1})\).
The rank of \(L_{v_x}\) equals the rank at \(\xi\) by maximality over the infinite field and by the nonvanishing minor at zero. The augmented matrix with column \(\eta\) has larger rank already at zero, hence also generically. This contradiction works in positive characteristic, since the parameter enters linearly.

For \(X=S^m,Y=T^n\), the target has dimension \(emn\) and the source has dimension \(d_Sm^2+d_Tn^2\). Simultaneous scalar maps are in the kernel. Under the displayed inequality take \(m=e\), \(n=2d_S\), dividing both by their greatest common divisor if desired. The target dimension is at least the source dimension, giving the strict rank inequality.
\end{proof}

The same rank test works for general \(X,Y\) killed by an ideal \(I\) if some extension has \(IZ=Y\). Indeed the boundary map \(I\otimes_A X\to Y\), \(a\otimes x\mapsto a\tilde x\) for any lift \(\tilde x\), is linear in the extension class by the pushout and pullback definition of Baer sum. Surjectivity gives a nonempty open set. Choose the maximum-rank point in this open set. Both generic members of the pencil then have \(Y=IZ\), so an isomorphism necessarily identifies these submodules and gives the same orbit equation. The differentiation step is specific to the transverse pencil. A moving family reparametrized by \(t^p\) still moves although its derivative vanishes.

The test applies also over \(s\), followed by Proposition~\ref{prop:ultra}. A nonzero extension between simples over \(s\) whose endomorphism dimensions differ by a factor of at least four suffices, since \(e\) is divisible by both dimensions. In characteristic \(p\ge5\) this covers every arrow between simples with different endomorphism dimensions. For comparison take the algebra \(L[z]/(z^2)\) over \(k\) with \(L/k\) a finite purely inseparable extension. Its simple has \(e=d_S=[L:k]\) and the algebra has finite type by Jordan form over \(L\). For \(L[z,w]/(z,w)^2\), the corresponding dimension is \(e=2[L:k]\) by applying \(\Hom(-,L)\) to the radical sequence. The pair \(J_2,tJ_2\) now moves already over the original base, since the central \(L\)-action forces each intertwiner to be \(L\)-linear.

\subsection{A criterion using truncations of bounded rank}

The next criterion allows the input dimensions to grow. The rank over a truncated polynomial ring stays fixed. Write \(R_h=k[z]/(z^h)\), and for a finite indecomposable \(C\) put \(d_C=\dim_k(\End_A C/\rad\End_A C)\). Write \([M:C]\) for direct-summand multiplicity over \(A\).

\begin{theorem}[Truncations at several scales]\label{thm:jets}
The following are equivalent over every field \(k\).
\begin{enumerate}
\item Condition \eqref{eq:family} holds.
\item There are integers \(r,B\ge1\) and an \(A\otimes_k k[z]\)-module \(P\), free of rank \(r\) over \(k[z]\), such that
\[
 d_C[P/z^hP:C]\le B\dim_k C
 \qquad(h\ge1,\ C\text{ any finite indecomposable over }A).
 \tag{J}\label{eq:jet}
\]
\item There are \(r\ge1\), lengths \(n_i\to\infty\), and \(A\otimes_k R_{n_i}\)-modules \(P_i\) free of rank \(r\) over \(R_{n_i}\) with the following property. For every fixed integer \(j\ge0\), put \(h=\lfloor n_i/2^j\rfloor\). For all sufficiently large \(i\), \(P_i/z^hP_i\) has no \(A\)-summand \(V^{\lceil h/2\rceil}\) with \(\dim_k V=r\).
\end{enumerate}
The modules in (3) need not be compatible. Any fixed fraction strictly between zero and one can replace the threshold \(1/2\) in the multiplicity.
\end{theorem}
\begin{proof}
Choose an indecomposable moving summand of a moving module over \(k(z)\) by Proposition~\ref{prop:ultra} and Lemma~\ref{lem:special}. The \(k[z]\)-span of the images of a basis under a basis of \(A\) is a stable free lattice \(P\) of full rank \(r\). Write the action in a lattice basis, with entries of degree at most \(d\), and let \(M_h=P/z^hP\).

Fix \(C\) of dimension \(c\). Both \(\Hom_A(C,M_h)\) and \(\Hom_A(M_h,C)\) are solution spaces modulo \(z^h\) of fixed polynomial systems of linear equations in \(rc\) unknowns, of degree at most \(d\) in \(z\). For the first space extend the source to \(C\otimes R_h\). For the second, take maps to \(C\otimes R_h\) and extract the coefficient of \(z^{h-1}\). The inverse sends \(g\) to \(m\mapsto\sum_{j=0}^{h-1}z^jg(z^{h-1-j}m)\).

In either space solutions lifting to \(k[[z]]\) have codimension at most \(rcd\) over \(k\). Indeed, for a matrix of generic rank \(l\), the valuations of its nonzero Smith factors over \(k[[z]]\) sum to at most \(ld\), by a nonzero \(l\)-minor. A factor of valuation \(a\) contributes \(\min(a,h)\) to the codimension.

For two lifted maps in opposite directions, every coefficient of their composite on \(C\) belongs to \(\rad\End_A C\). Over \(k(z)\) the composite lies in the extended radical because \(C_{k(z)}\) is indecomposable and cannot split off the moving indecomposable. Both Hom spaces extend from \(k(z)\) to \(k((z))\) by linear algebra. All products therefore lie in the scalar extension of that radical there. Taking coefficients proves the assertion. In particular the composite over \(k\) lies in the radical after reduction and coefficient extraction.

Put \(m=[M_h:C]\). Projecting the two Hom spaces onto the \(C\)-summands and reducing modulo the radical gives a column and a row of length \(m\) over the residue division ring. Products through other indecomposables vanish modulo the radical. The projections are surjective, and the images of the liftable maps are orthogonal for row times column. Composing this pairing with any nonzero \(k\)-linear functional on the division ring gives a perfect \(k\)-pairing. Thus \(m d_C\le 2rcd\), proving (2) with \(B=\max(1,2rd)\).

For (2) to (3), take the reductions of \(P\). Any \(V\) of dimension \(r\) has an indecomposable summand \(C\) of dimension at most \(r\), and its multiplicity in \(M_h\) is at most \(Br\).

Assume (3). For a nonprincipal ultrafilter \(\mathcal U\) put \(T=\prod_{\mathcal U}k[[z]]\), and let \(v\) denote the \(z\)-adic order with \(v(0)=\infty\). Set
\[
 \mathfrak p=\{[f_i]\in T:\text{ for some real }\delta>0,\
 v(f_i)\ge\delta n_i\text{ for }\mathcal U\text{-almost all } i\},
 \qquad K=\operatorname{Frac}(T/\mathfrak p).
\]
This is a prime ideal. An element outside it has order \(o(n_i)\) along the ultrafilter, and orders add under multiplication. Lift the action entries in free bases to power series. Each multiplication and unit identity holds modulo \(z^{n_i}\), so we get an \(r\)-dimensional \(A_K\)-module \(W\).

Two preservation facts are needed. For any finite division algebra \(D/k\) the least order of the coordinates of a series in \(D[[z]]\) is additive under products by the leading coefficient. Applying this to sequences in a fixed basis shows that \(D\otimes_k(T/\mathfrak p)\) has no zero divisors. Localizing gives a finite-dimensional division algebra over \(K\). Thus constant indecomposables stay indecomposable over \(K\). Also \(K/k\) is separable. In characteristic \(p\), for \(a_l\in k\) independent over \(k^p\),
\[
 v\big(\textstyle\sum_l a_l f_l^p\big)=p\min_l v(f_l)
 \qquad(f_l\in k[[z]]) .
\]
Passing to the quotient and clearing denominators gives the independence test of Proposition~\ref{prop:ultra}.

If \(W\) split off a constant module, Krull--Schmidt would now give \(W\simeq V_K\) with \(\dim_k V=r\). Clear denominators in an isomorphism and its inverse, and lift the resulting matrices to \(T\). Their intertwining equations and their composite on the \(V\)-side, equal to \(a1_V\) modulo \(\mathfrak p\) for \(a\notin\mathfrak p\), have only finitely many errors. Thus all equations hold modulo \(z^{\lfloor\delta n_i\rfloor}\) for a common \(\delta>0\) on a set in \(\mathcal U\). Choose a fixed \(j\) with \(2^{-j}<\delta\). For \(h=\lfloor n_i/2^j\rfloor\), write \(a_i=z^{e_i}u_i\) with \(u_i\) a unit and \(e_i=o(n_i)\) along \(\mathcal U\). After rescaling by \(u_i^{-1}\) the maps modulo \(z^h\) have composite \(z^{e_i}1_V\). Insert the coefficients of degrees \(0,\ldots,h-e_i-1\) and project onto degrees \(e_i,\ldots,h-1\). This splits \(V^{h-e_i}\) off \(P_i/z^hP_i\) over \(A\), contradicting (3) since \(e_i/h\to0\) along \(\mathcal U\).

Apply the separating-basis and restriction argument of Proposition~\ref{prop:ultra} to the finitely many entries of \(W\) in \(K\). It uses only separability and the failure to split off a constant module. This gives (1).
\end{proof}

\begin{remark}[Successive extension tests]\label{rem:lift}
For an action \(\sum_{i<h}z^i\rho_i\), extending to order \(h+1\) amounts to solving the linear equations
\[
 \rho_h(ab)-\rho_0(a)\rho_h(b)-\rho_h(a)\rho_0(b)
       =\sum_{0<i<h}\rho_i(a)\rho_{h-i}(b),\qquad \rho_h(1)=0.
\]
When solutions exist, differences modulo conjugation by \(1+z^h T'\) give \(\operatorname{Ext}^1_A(M_1,M_1)\), where \(M_1\) has action \(\rho_0\). Indeed a difference is exactly an upper off-diagonal block for a self-extension, and changing a splitting adds the corresponding commutator. This keeps all earlier coefficients fixed. The existence of arbitrarily long truncations as in (3) remains a separate requirement. For related work on compatible towers and Pr\"ufer modules see \cite[Section~3]{Ringel} and \cite[Section~8]{Hexagon}.
\end{remark}

\begin{example}[Loss of information at increasing orders]\label{ex:jet}
For \(A=k[x,y]/(x,y)^2\), let \(x,y\) act on \(R_{2m}\) by \(z^m,z^{m+1}\). The maps from the first \(m\) coefficients to the last \(m\) are \(1_m\) and a single nilpotent Jordan block. The endomorphism ring maps onto the centralizer of that block with square-zero kernel, so the module is indecomposable. Yet each truncation of length at most \(m\) is a sum of simples and the coefficientwise limit is constant. This explains the use of intermediate lengths in the proof. It leaves open what can be inferred by a different argument from the last level alone.
\end{example}

\begin{theorem}[One self-extension]\label{thm:arc}
For infinite \(k\), condition \eqref{eq:family} is also equivalent to the existence of a finite indecomposable \(C\) and a nonzero \(\eta\in\operatorname{Ext}^1_A(C,C)\) with the following property. For arbitrarily large \(n\) there is an \(A\otimes R_n\)-module \(P_n\), free over \(R_n\), with an identification \(P_n/zP_n=C\), such that
\begin{enumerate}
\item the self-extension \(P_n/z^2P_n\), identifying the lower copy by multiplication by \(z\), represents \(\eta\),
\item the reduction \(\End_{A\otimes R_n}(P_n)\to\End_A C\) is onto.
\end{enumerate}
For sufficiency \(C\) need not be indecomposable. The liftings need not respect products of endomorphisms.
\end{theorem}
\begin{proof}
Assume \eqref{eq:family}. By Proposition~\ref{prop:ultra} and
Krull--Schmidt we may choose infinitely many pairwise nonisomorphic
finite indecomposables over \(k\) of one dimension \(r\). Passing to a
subfamily fixes their endomorphism dimension \(e\). In the affine scheme
of unital actions on \(k^r\), let \(\Sigma\) be the union of their
\(\mathrm{GL}_r(k)\)-orbits and give its closure the reduced structure.
Every orbit closure has dimension \(r^2-e\). Indeed the stabilizer
is open in the endomorphism space and the rational group is dense
in the geometric group since \(k\) is infinite. Distinct orbits have
distinct closures, since geometric orbits are locally closed and
isomorphisms descend by the determinant test in the proof of
Proposition~\ref{prop:ultra}. If every component had dimension at
most \(r^2-e\), each of the infinitely many irreducible orbit closures
would be a component, contradicting noetherianity.

Choose a component of dimension greater than \(r^2-e\).
The points of \(\Sigma\) away from the other components are dense
in it. Its coordinate ring embeds by evaluation in a product of copies
of \(k\). After extending scalars the evaluation remains injective,
as one sees by expanding the finitely many coefficients of any relation
in a vector-space basis of the extension field. Thus the component is
geometrically reduced. Choose \(C\) among these points in its smooth
locus \cite[Tag 056V]{Stacks}. A tangent vector outside the space of
commutators exists since that space has dimension \(r^2-e\).
By Remark~\ref{rem:lift} it gives a nonzero self-extension.
Smoothness lifts the corresponding map on this component successively
through all \(R_n\) \cite[Tag 02H6]{Stacks}. All minors of size
\(r^2-e+1\) in the endomorphism equations vanish identically on the
component by density, and a minor of size \(r^2-e\) is a unit at \(C\).
Over each \(R_n\) the corresponding pivot block remains invertible
and the complementary Schur complement vanishes by the larger minors.
Lifting arbitrary free coordinates in the kernel therefore lifts every
endomorphism.

Conversely put \(r=\dim_k C\) and choose free bases lifting a fixed basis of \(C\). By changing bases by \(1+zT'\) arrange that the first coefficient is the same representative of \(\eta\) throughout. Take a nonprincipal ultrapower \(F\) of \(k\) and the ultraproduct of each fixed coefficient as \(n\to\infty\). This gives an action on \(F[[z]]^r\), since each coefficient identity uses finitely many entries. Lift a basis of \(\End_A C\) by the same procedure. The endomorphism dimension over \(K=F((z))\) is exactly \(e=\dim_k\End_A C\), by independence modulo \(z\) and a rank minor at zero. Constant indecomposables remain indecomposable over \(K\) by \L o\'s' theorem on their residue division rings and the leading coefficient of a Laurent series. The field \(K/k\) is separable by the independence test of Proposition~\ref{prop:ultra} applied first in \(F\) and then coefficientwise.

If the generic module were a summand of a constant, Krull--Schmidt
would identify it with \(V_K\) for a finite \(A\)-module \(V\).
Let \(\overline F\) be an algebraic closure of \(F\).
Every polynomial over \(\overline F\) vanishing on the geometric orbit
of \(V\) vanishes on the formal action over \(\overline F((z))\).
Its value already belongs to \(\overline F[[z]]\), so reduction modulo
\(z\) puts \(C\) in that orbit closure. The two orbits have the same
dimension \(r^2-e\). The boundary of an orbit has smaller dimension,
hence \(C\) and \(V\) lie in the same orbit and are isomorphic over \(k\)
by the determinant test. The intertwiner equations from constant \(C\)
to the formal action now have equal rank at zero and generically.
A unit pivot minor lifts the identity to an intertwiner over \(F[[z]]\),
invertible because its determinant reduces to \(1\).
Reduction modulo \(z^2\) splits \(\eta_F\), impossible since Ext
commutes with field extension. Thus the generic module is not a
summand of any constant. Applying the descent argument of
Proposition~\ref{prop:ultra} inside the separable extension \(K/k\)
to the field generated by the generic action entries finishes the proof.
\end{proof}

\begin{corollary}\label{cor:derivation}
Put \(D=\End_A C\), \(E=\operatorname{Ext}^1_A(C,C)\). Suppose \(\operatorname{Ext}^2_A(C,C)=0\), \(E\) contains a nonzero element commuting with \(D\), and every \(k\)-derivation \(D\to E\) is inner. Then \eqref{eq:family} holds over infinite \(k\). This includes \(D=k\), \(E\ne0\) with the indicated vanishing.
\end{corollary}
\begin{proof}
Start with the central class as the order-two lift. An endomorphism lifts precisely when its pushout and pullback of the class agree, so surjectivity holds at order two. Assume it at order \(h\). The right side in Remark~\ref{rem:lift} is a two-cocycle for the normalized bar complex with coefficients in \(\End_k C\), by expanding associativity modulo \(z^{h+1}\). This complex computes \(\operatorname{Ext}^*_A(C,C)\) by the bar resolution of \(C\). Vanishing in degree two supplies a lift \(\rho\) to order \(h+1\).

For \(a\in D\) lift it to an endomorphism at order \(h\) and then to a matrix \(H_a\) at order \(h+1\). The coefficient of \(z^h\) in \([H_a,\rho(-)]\) is a one-cocycle by the product rule. Its class \(\delta(a)\in E\) is independent of the matrix lift since a change in degree \(h\) contributes a commutator. It is independent also of the choice at order \(h\). Indeed the difference is \(z\) times an endomorphism at order \(h-1\). Every such endomorphism lifts to order \(h\), by successively subtracting lifts of constant terms and dividing by \(z\), using surjectivity onto \(D\). Multiplying that lift by \(z\) produces a commuting difference at order \(h+1\).

Addition and multiplication of lifts show that \(\delta\) is a derivation. Replacing \(\rho\) by \(\rho+z^h b\) for a one-cocycle \(b\) adds \(a[b]-[b]a\) to \(\delta(a)\). Choose \(b\) cancelling the inner derivation. Each lift can now be corrected in degree \(h\) to commute. Induction gives Theorem~\ref{thm:arc}.
\end{proof}

\begin{example}[Two independent requirements]\label{ex:orders}
For \(A=k[x]/x^q\), \(q\ge2\), the action \(x=z\) on \(R_q\) lifts every endomorphism of the simple and gives a nonsplit first-order class. No rank-one continuation of that class exists to order \(q+1\), since \((z+O(z^2))^q\) has initial term \(z^q\). Even among algebras of finite type, the obstruction can first occur arbitrarily late. Conversely \(x=zJ_2\) over \(k[[z]]\) for \(q=2\) gives a nonsplit first-order class at a sum of two simples and continues to every order. The endomorphism dimension drops from four to two. The generic module is constant, and the required lifting of endomorphisms fails.
\end{example}

\subsection{A test on all ranks of the extension action}

For the incidence argument let \(k\) be infinite. Choose an ideal \(I\) with \(I^2=0\), \((\rad A)I=0\) and \(A/I\) of finite type. In seeking to prove \eqref{eq:family} for an infinite-type algebra one may first take a quotient of minimal dimension of infinite type, and then the last nonzero radical power in that quotient. Families inflate. Fix a finite \(A/I\)-module \(X\) and a semisimple \(A\)-module \(Y\). In \(E=\operatorname{Ext}^1_A(X,Y)\) use the open set \(U\) with \(IM=Y\) in the middle term \(M\). Assume \(U\ne\varnothing\), \(X\ne0\), and use \(L_\xi\) from Proposition~\ref{prop:pencil}, extended to this pair by the same pullback and pushout formula. Put
\[
 R=\End_A X,\quad P=\End_A Y,\quad G=R^\times\times P^\times,\quad
 g=\dim_k R+\dim_k P,\]
\[
 \mathcal I=\{(\xi,N,T)\in U\times R\times P:L_\xi(N,T)=0\}.
\]
Dimension of a set of rational points means the dimension of its Zariski closure over an algebraic closure. In particular we retain only the closure of the points over \(k\). For nilpotent \(N\) on \(X\) let \(\alpha_j=\dim_k\ker N^j-\dim_k\ker N^{j-1}\). Let \(\mathcal I_\alpha\) denote the part with \(N,T\) nilpotent and these prescribed columns on \(X\). Write \(\|\alpha\|^2=\sum_j\alpha_j^2\).

\begin{proposition}[Incidence and uniformity]\label{prop:inc}
There are infinitely many middle terms up to isomorphism for this pair if and only if \(\dim\mathcal I>g\). Suppose now that every pair has only finitely many orbits. Then \(g-\dim\mathcal I_\alpha\ge1\) for each nonempty stratum. Under this supposition \(A\) has finite type if and only if, for some \(\epsilon>0\) independent of the pair and the columns,
\[
                 g-\dim\mathcal I_\alpha\ge\epsilon\|\alpha\|^2 .
                 \tag{U}\label{eq:uniforminc}
\]
\end{proposition}
\begin{proof}
For \(\xi\in U\), \(H=\ker L_\xi\) is a subalgebra of \(R\times P\) with unit group the stabilizer. The endomorphisms of \(M\) map onto \(H\) by the defining pushout--pullback equality, with square-zero kernel \(\Hom_A(X,Y)\). The orbit dimension is \(g-\dim H\) since both unit groups are open in vector spaces. The rational orbit is dense in the geometric orbit. Distinct rational orbits have distinct closures. Indeed geometric orbits are locally closed, and an invertible solution to the linear intertwining equations over an extension gives one over \(k\) by nonvanishing of the product of the two determinants.

Over each orbit the total incidence has irreducible closure of dimension \(g\), by conjugating \(H\) along \(G\) with fibres of dimension \(\dim H\). Distinct such closures project to sets with distinct closures. Infinitely many of them therefore force dimension greater than \(g\), by noetherianity. A finite union has dimension \(g\). Nilpotence excludes the identity in every fibre, giving the strict inequality for a finite union.

For an indecomposable \(M\), \(H\) is local. Put \(e=\dim_k H/\rad H\). On a dense open in \(\rad H\) the columns of \(N\) are constant, by maximizing the ranks of its finitely many powers. Saturating this open by \(G\) gives dimension \(g-e\). A simple \(H\)-submodule of \(X\) has dimension \(e\) and is killed by \(\rad H\). Thus for these columns
\[
      \epsilon\|\alpha\|^2\le g-\dim\mathcal I_\alpha\le e\le\alpha_1 .
\]
It follows that \(\dim_k X=\sum_j\alpha_j\le\|\alpha\|^2\le\epsilon^{-2}\). Also \(\dim_k Y\le(\dim_k I)\dim_k X\). There are only finitely many pairs within these bounds since \(A/I\) has finite type. This proves sufficiency.

For necessity let \(M_i\) be the finite list of indecomposables and write \(M=\bigoplus M_i^{n_i}\), \(X_i=M_i/IM_i\), \(D_i=\End_A M_i/\rad\End_A M_i\), \(d_i=\dim_k D_i\). The quotient of \(H\) by its radical is the product of \(\operatorname{Mat}_{n_i}(D_i)\) over present types. Nilpotence is detected there. Fix the columns \(\beta_{ij}\) of each nilpotent matrix over \(D_i\), using zeros for absent types. The resulting stratum has codimension
\[
                         b=\sum_{i,j}d_i\beta_{ij}^2
\]
in \(H\). Indeed nilpotent Jordan chains exist over division rings, and intertwiners between chains of lengths \(a,c\) have dimension \(d_i\min(a,c)\). This gives the centralizer dimension, hence the codimension by conjugation and linear projection.

As an \(H\)-module, \(X\) has \(\dim_k X_i/d_i\) composition factors of each present type \(i\). Apply the idempotent projecting onto one copy of \(M_i\) to a composition series to see this. Kernels on a filtered vector space have dimension at most the sum on the factors. Hence
\[
 \sum_{j\le l}\alpha_j\le\sum_{j\le l}v_j,\qquad
 v_j=\sum_i(\dim_k X_i)\beta_{ij}.
\]
Multiply by \(\alpha_l-\alpha_{l+1}\) and sum. Cauchy--Schwarz gives
\(\|\alpha\|^2\le\sum_jv_j^2\le b\sum_i(\dim_k X_i)^2/d_i\).
Imposing \(\alpha\) cannot decrease the codimension in \(H\). Saturation over the orbit thus has dimension at most \(g-b\). Taking the finite union over orbits and partitions proves \eqref{eq:uniforminc}.
\end{proof}

The distinction between strict and uniform inequalities matters. In a hypothetical infinite-type example with finitely many orbits in each pair, unbounded indecomposables would give positive ratios \((g-\dim\mathcal I_\alpha)/\|\alpha\|^2\) tending to zero. Passing to a limit alone would give no pair of nonpositive defect.

\begin{corollary}[The separated form]\label{cor:rsz}
Let \(S_l\) be the simple modules up to isomorphism, \(d_l=\dim_k\End_A S_l\) and \(e_{il}=\dim_k\operatorname{Ext}^1_A(S_l,S_i)\). The algebra \(A/(\rad A)^2\) has finite type precisely when
\[
 q(x,y)=\sum_l d_lx_l^2+\sum_i d_i y_i^2-\sum_{i,l} e_{il}x_l y_i
\]
is positive definite. This holds over any field. Otherwise a pencil as
in Proposition~\ref{prop:pencil} gives \eqref{eq:family} for \(A\),
using \(k^{\mathrm{sep}}\) for the pencil if \(k\) is finite.
\end{corollary}
\begin{proof}
The extension spaces are unchanged on passing to this quotient since every middle term is killed by the radical squared. Work in the quotient, first over an infinite field, and take \(I\) equal to its radical. If \(q\) fails to be positive definite, there is a nonzero nonnegative integral vector with \(q\le0\). For a negative value take absolute values, approximate by rationals and clear denominators. In the positive semidefinite singular case take a nonzero rational kernel vector and use absolute values. Taking these multiplicities gives \(\dim E\ge g\). The simultaneous identity belongs to every kernel. Proposition~\ref{prop:pencil} applies to the full space, regardless of the canonical open.

Conversely assume \(q\) positive definite. We obtain a dimension bound directly, without any hypothesis on the number of orbits. Both ends are semisimple. Fix nilpotent columns \(\gamma_{lj}\), \(\mu_{ij}\) on their multiplicity spaces over the respective division rings. Their codimension in \(R\times P\) is \(\sum_{l,j}d_l\gamma_{lj}^2+\sum_{i,j}d_i\mu_{ij}^2\). The space of compatible extension classes before imposing the open condition has dimension \(\sum_{i,l,j}e_{il}\gamma_{lj}\mu_{ij}\). Put the nilpotents in Jordan form. Each pair of blocks contributes their minimum length times \(e_{il}\), since only zeroes and ones occur in the blocks. This argument needs no splitting of the algebra or separability of the division rings. The incidence is thus of dimension at most
\[
                 g-\sum_j q(\gamma_{\cdot j},\mu_{\cdot j}).
\]
The dimension count follows also by covering the base by pivot minors of the linear equations for \(\xi\). For each fixed pair there are finitely many partitions. Since \(\alpha_j=\sum_l(\dim_k S_l)\gamma_{lj}\), positive definiteness gives \eqref{eq:uniforminc}. The indecomposable bound in the proof of Proposition~\ref{prop:inc} did not require orbit finiteness. Brauer--Thrall~I \cite[Section~3.2]{Ringel} therefore gives finite type.

For finite \(k\), set \(s=\bar k=k^{\mathrm{sep}}\).
Finite type is equivalent before and after extending to \(s\).
Descent was proved in Proposition~\ref{prop:source}. In the other
direction each finite module over \(s\) is defined over a finite
separable extension of \(k\), so by the separability splitting in
Lemma~\ref{lem:descent} it is a summand of the scalar extension of a
finite module over \(k\). Krull--Schmidt gives the assertion.

By Wedderburn's little theorem each simple has a finite field of
endomorphisms of degree \(d_i\). The radical extends since the
semisimple quotient is separable. Splitting its matrix factors over
\(s\) replaces \(S_i\) by a sum of \(d_i\) distinct simples permuted
transitively by Frobenius, each occurring once. The separated form over
\(s\) restricts to \(q\) on the Frobenius-fixed real subspace, by
repeating each coordinate on its orbit. This follows for the mixed
coefficients by base change of \(\operatorname{Ext}^1\) and additivity.
If the split form has least eigenvalue at most zero, its real symmetric
matrix has a nonzero nonnegative eigenvector for that eigenvalue.
Indeed replacing a unit minimizer by its coordinatewise absolute value
cannot increase the form since the off-diagonal entries are nonpositive.
Averaging this vector over the finite permutation group generated by
Frobenius gives a nonzero invariant eigenvector for the same eigenvalue.
Thus positive definiteness is equivalent for the two forms.
The infinite-field case over \(s\) gives both assertions.
\end{proof}

This recovers the classical separated-species test by an incidence calculation. Compare the valued-graph approach of Dlab and Ringel \cite{DR}. In particular the fixed-dimension step for an infinite-type algebra with infinite-type radical-square-zero quotient is independent of both recent preprints.

\begin{example}[A family missed by the maximum rank]\label{ex:star}
Use the quiver with four arrows from the centre to four distinct leaves. Take dimension three at the centre and one at each leaf. The extension matrices are four rows of length three. A projective frame has only simultaneous scalars as stabilizer, so \(L_\xi\) has rank \(9+4-1=12=\dim E\). Yet the rows
\[
             (1,0,0),\quad(0,1,0),\quad(1,1,0),\quad(1,t,0)
\]
lie in the canonical open and move by the cross ratio in their common plane. The first three labelled lines force a scalar on the plane. On the rank-two locus with distinct lines, of dimension \(2(4+3-2)=10\), the orbit has dimension nine. Indeed the stabilizer has one scalar on the plane and three free coordinates for a complementary vector. Here \(\dim\mathcal I>g\) even though the maximum rank is full. The family has a fixed central simple summand. Removing it gives the familiar indecomposable family of dimension six. Taking the path algebra over a finite purely inseparable extension \(L/k\) and viewing it over \(k\) preserves the example, with dimensions multiplied by \([L:k]\), since the central action forces \(L\)-linearity.
\end{example}

\begin{proposition}[Several unobstructed directions]\label{prop:hered}
Over any field, condition \eqref{eq:family} follows if some nonzero finite \(A\)-module \(C\) satisfies
\[
 \operatorname{Ext}^2_A(C,C)=0,\qquad
 \dim_k\operatorname{Ext}^1_A(C,C)\ge\dim_k\End_A C.
\]
In particular this gives the fixed dimension for any algebra having a representation-infinite hereditary quotient.
\end{proposition}
\begin{proof}
Write \(r=\dim_k C\), \(e=\dim_k\End_A C\). Choose \(e\) independent self-extension classes, represented by one-cocycles \(b_i\) for the action \(\rho_0\). The first-order deformation
\(\rho_0+\sum_{i=1}^e t_i b_i\) modulo the square of the variable ideal extends to an action \(\rho\) over \(k[[t_1,\ldots,t_e]]\). Indeed, for each monomial of the next total degree the associativity defect is a two-cocycle by the argument of Corollary~\ref{cor:derivation}. The degree-two cohomology vanishes, so all these defects can be cancelled independently.

Embed the series ring into the iterated Laurent series field \(K=k((t_1))\cdots((t_e))\). This extension preserves finite division algebras and is separable, by iteration of the leading-coefficient and independence tests. Choose constant matrices \(H_l\) whose commutators with \(\rho_0\) form a basis of the orbit tangent space, of dimension \(r^2-e\). In the space of tuples indexed by a basis of \(A\), the \(r^2\) vectors
\[
                  [H_l,\rho],\qquad \partial_{t_i}\rho
\]
are independent over \(K\), by a minor nonzero at the origin. If the generic module split off a constant, it would be constant by Krull--Schmidt. Differentiating a conjugation of a constant action would put all these vectors in the commutator space of \(\rho\), of dimension at most \(r^2-1\). This is impossible. Descent as in Proposition~\ref{prop:ultra} gives \eqref{eq:family}.

For a hereditary algebra of infinite type the valued graph is not Dynkin \cite[Theorem~9.12]{RS}. Equivalently its symmetrized Euler form is not positive definite by the valued Dynkin criterion \cite{DR}. In simple multiplicities the quadratic form is
\(\sum_i d_i x_i^2-\sum_{i,l}e_{il}x_i x_l\), with weights as in Corollary~\ref{cor:rsz} computed in the hereditary algebra. Indeed the diagonal weights symmetrize the valuations \(e_{il}/d_i,e_{il}/d_l\). Taking absolute values and rationalizing as there gives a nonzero nonnegative integral vector of nonpositive value. The corresponding semisimple \(C\) satisfies the two conditions. Apply the proposition in the quotient and inflate the family.
\end{proof}

\subsection{The generic relation}
Write \(K=k(t)\). By Propositions~\ref{prop:ultra} and~\ref{prop:source} we may choose a moving module \(V\) of least dimension \(r\). Every module of smaller dimension over a purely transcendental extension in finitely many variables is constant by Lemma~\ref{lem:special}. We recall and prove the necessary image properties from \cite[Lemma~3.1]{Hexagon}. With
\[
 Z=\End_{A_K}(V),\qquad W=(\rad Z)V,\qquad U=V/W,\qquad \pi:V\to U ,
\]
every \(A_{k(x,y)}\)-map \(V(y)\to V(x)\) has image in \(W(x)\).
Indeed \(V\) is indecomposable by minimality, so \(Z\) is local and \(W\ne V\). The image of such a map has smaller dimension and is constant. In the factorization through this image interchange \(x,y\) in the surjection alone, using a constant model of the image. This gives a noninvertible endomorphism of \(V(x)\) with the same image. Radicals of finite algebras commute with purely transcendental extensions, giving the assertion.

Every \(A\)-linear endomorphism of the restriction of \(V\) to \(k\) preserves \(W\). First an \(A_K\)-map \(W\to V\) lands in \(W\): precompose with each element of \(\rad Z\) corestricted to \(W\). Each composite is a nonunit and the images of these corestrictions span \(W\). Now \(W=C_K\) for a finite \(A\)-module \(C\). On each \(C\otimes b\) for \(b\) in a \(k\)-basis of \(K\), the restriction of an \(A\)-map extends to an \(A_K\)-map \(C_K\to V\). This proves invariance. Denote the image of \(\End_A(V)\) in \(\End_k(U)\) by \(E_0\), and use the two scalar actions \((a f b)(u)=a f(bu)\).

Set \(R=K\otimes_k K\), the localization of \(k[x,y]\) inverting nonzero polynomials in either variable separately. A star denotes \(K\)-linear duality. Form the finite \(R\)-module
\[
 H=\operatorname{im}\big(U^*\otimes_A V\longrightarrow V^*\otimes_A V\big).
\]
These tensors are over \(A\) over the ground field \(k\), so the two \(K\)-actions are independent. Finiteness follows from finite bases on both sides. The module \(H\) is torsion. After extension to \(k(x,y)\), dualizing the map gives composition of the maps \(V(y)\to V(x)\) with \(\pi(x)\), hence zero. The ring \(R\) is a localization of \(K[y]\), a principal ideal domain. Thus \(H\) is finite-dimensional over the left \(K\). Pairing by \(\lambda\otimes v\mapsto\lambda(fv)\) identifies
\[
 E_0=\Hom_{K\text{-left}}(H,K).
\]
Indeed a left \(K\)-functional on \(V^*\otimes_A V\) is exactly an \(A\)-map \(V\to V\), using the finite \(K\)-double dual on the output. Functionals on \(H\) extend to the whole space. Restriction to \(H\) records precisely the induced map on \(U\). The action of \(R\) on the dual is by precomposition with scalar multiplication on \(H\). It follows that \(H\) and \(E_0\) have the same annihilator.

\begin{lemma}\label{lem:balanced}
Every irreducible factor of the annihilator of \(H\) in \(R\), represented by a mixed irreducible \(Q(x,y)\) in \(k[x,y]\) (that is, one of positive degree in each variable), satisfies \(\deg_x Q=\deg_y Q\).
\end{lemma}
\begin{proof}
For any nonzero \(K\)-\(K\) subbimodule \(B\) of \(E_0\), the sum \(BU\) of the images of its maps equals \(U\). Otherwise its preimage in \(V\) is a proper \(A_K\)-submodule, hence isomorphic to \(C_K\) for some finite \(A\)-module \(C\). Write \(i:C_K\hookrightarrow V\) for the inclusion. The map
\[
  V^*\otimes_A V \xrightarrow{i^*\otimes1}
  (C_K)^*\otimes_A V \simeq K\otimes_k(\Hom_k(C,k)\otimes_A V)
\]
annihilates \(H\), since the target is free over \(R\) by taking a basis over the second copy of \(K\). Every lift of an element of \(B\) factors through \(i\). By the pairing above all such elements are zero, a contradiction.

Take a simple subbimodule \(F\simeq R/(Q)\) on the \(Q\)-primary component of \(E_0\). It exists by finite length over the localized principal ideal domain. Composition is balanced over \(K\) because the right scalar action on one factor is precomposition and the left action on the next is postcomposition. Since \(FU=U\), the images of all products of \(n\) maps from \(F\) span \(U\) by induction. The composition map \(F^{\otimes_K n}\to E_0\) thus has nonzero image for every \(n\ge1\). Put \(\rho=\deg_y Q/\deg_x Q\). We verify that every simple constituent of this tensor power, viewed with its two outer scalar actions, has ratio of left to right dimensions \(\rho^n\).

Write the successive copies as fields \(F_i=k(t_{i-1},t_i)\) with relation \(Q(t_{i-1},t_i)=0\), and \(K_i=k(t_i)\). The tensor product is a commutative finite-dimensional algebra over \(K_0\). In each residue field \(L\) of this algebra all \(F_i\) embed. The tower law gives
\[
 \frac{[L:K_0]}{[L:K_n]}
 =\prod_{i=1}^n\frac{[F_i:K_{i-1}]}{[F_i:K_i]}=\rho^n .
\]
The outer scalar actions on \(L\) generate the compositum \(K_0K_n\) inside \(L\), since the algebra they generate is a finite-dimensional domain over \(K_0\). As an outer bimodule \(L\) is therefore a sum of copies of that field, each with the same ratio. Filtering the tensor algebra by its simple module factors proves the assertion even when that algebra has nilpotents. The nonzero image in \(E_0\) supplies one of these ratios for every \(n\). Finite length of \(E_0\) allows only finitely many ratios. Hence \(\rho=1\).
\end{proof}

\subsection{A bound for polynomial recurrences}
For a nonzero polynomial \(P=\sum_{i=0}^d P_i(x)y^i\) with \(P_d\ne0\) write
\((Pz)_j=\sum_i P_i(x)z_{j+i}(x)\) for \(0\le j\le m-d\) on sequences indexed from \(0\) to \(m\).

\begin{lemma}\label{lem:rec}
Suppose each irreducible factor of \(P\) has equal positive degrees in \(x\) and \(y\). For fixed \(C\ge0\), the \(k\)-dimension of the space of sequences \(z_0,\ldots,z_m\) of polynomials of degree at most \(m+C\) with \(Pz=0\) is bounded independently of \(m\).
\end{lemma}
\begin{proof}
A constant \(P\) forces every term to vanish. First let \(P=Q\) be irreducible of bidegree \((d,d)\) and \(m\ge d\). If a solution is nonzero with maximum degree \(L\), set \(Z_0=\sum_{j=0}^m z_j y^{m-j}\). The recurrence says precisely
\[
 Q Z_0=B+y^{m+1}A_0,\qquad
 \deg_y B,\deg_y A_0<d,\quad \deg_x B,\deg_x A_0\le L+d .
\]
Neither boundary polynomial vanishes, since otherwise \(Q\) would divide the other, contradicting its \(y\)-degree. Since \(Q\) has positive degree in both variables and is irreducible, it is primitive over \(k[y]\). By Gauss's lemma both boundary polynomials remain nonzero modulo \(Q\) over \(k(y)\). Write \(a=\mathrm{lc}_x(Q)\) and, for either boundary polynomial \(D_0\), put
\[
 R(D_0)=a^{L+d-\deg_x D_0}\operatorname{Res}_x(Q,D_0).
\]
This equals \(a^{L+d}\) times the field norm of \(D_0\) modulo \(Q\), including in the inseparable case. Hence \(R(B)=(-y^{m+1})^d R(A_0)\ne0\). The determinant defining the resultant gives
\[
 d(m+1)\le \deg_y R(B)
 \le d(L+d)+d(d-1),\qquad L\ge m-2d+2.
\]
Choose \(g\in k[x]\) coprime to \(Q_d\) with \(\deg g>C+2d\), for instance a sufficiently high power of an irreducible not dividing \(Q_d\). The residues of the first \(d\) terms modulo \(g\) determine a solution uniquely. If those residues vanish, the recurrence makes every term divisible by \(g\). Division by \(g\) would contradict the last lower bound for a nonzero solution. Thus the dimension is at most \(d\deg g\).

For \(P=Q P'\), applying \(Q\) first reduces the last index from \(m\) to \(m-d\) and increases the degree bound by at most \(d\). Apply induction to \(P'\) with constant \(C+2d\) and add the bound for the kernel of \(Q\). The finitely many short lengths can be bounded separately.
\end{proof}

\begin{remark}
Equal bidegrees of the product do not suffice. Take \(P=(y^2-x)(y-x^2)\) of bidegree \((3,3)\). All solutions of \(z_{j+2}=xz_j\) also solve this recurrence. Already with \(C=0\), put \(z_{2i}=x^i a(x)\), \(z_{2i+1}=0\), where \(\deg a\le\lceil m/2\rceil\). Their dimension tends to infinity. This example explains the factorwise condition in Lemma~\ref{lem:balanced}.
\end{remark}

\subsection{Finite truncations}
\begin{proof}[Proof of Theorem~\ref{thm:linear}]
Choose a basis \(e_1,\ldots,e_r\) of \(V\) adapted to \(W\). Inside the restriction of \(V\) let
\[
 X_N=\sum_{i=1}^r\sum_{j=0}^N A\,t^j e_i,\qquad
 X_\infty=\bigcup_N X_N.
\]
In these coordinates one fixed nonzero \(b(t)\) clears the denominators of all \(A\)-action matrices, and \(bX_N\) consists of vectors of polynomials of degree at most \(N+c\) for a fixed \(c\ge0\). In particular \(\dim_k X_N\le r(N+c+1)\).

Choose \(P\in k[x,y]\) representing a generator of the annihilator ideal of \(H\) in \(R\), retaining just the mixed factors of Lemma~\ref{lem:balanced}, with their multiplicities. Write \(d=\deg_y P\). The classes
\[
       (\alpha\pi)\otimes e_i \quad\text{in}\quad V^*\otimes_A X_\infty
\]
for the coordinate forms \(\alpha\) of \(U\) become annihilated by \(P\) upon inverting all nonzero polynomials of \(k[y]\) on the second factor. Indeed this localization replaces \(X_\infty\) by \(V\). Thus one fixed \(0\ne q\in k[y]\) makes \(P(x,y)q(y)\) kill all the indicated classes before localization. This step removes possible factors in \(y\) alone. Tensor products commute with filtered unions as colimits. Choose \(D_0\ge\deg q+d\) such that all these zero relations hold in \(V^*\otimes_A X_{D_0}\). There are only finitely many relations. Multiplication of the second factor by \(t^j\) transports them to \(V^*\otimes_A X_N\) whenever \(0\le j\le N-D_0\).

Put \(m'=N-D_0+d\) for \(N\ge D_0\) and let \(S_N\) be the \(k\)-span of \(q(t)t^j e_i\) for \(0\le j\le m'\). Then \(S_N\subseteq X_N\) and its codimension is bounded independently of \(N\). For each \(f\in\End_A(X_N)\) pair the transported tensors with \(X_N\xrightarrow{f}X_N\hookrightarrow V\). For each \(i,\alpha\) we obtain
\[
 z_j(x)=b(x)\,\alpha\pi f(q(t)t^j e_i)\big|_{t=x},
 \qquad 0\le j\le m',\qquad Pz=0 .
\]
Their degrees are at most \(N+c=m'+D_0-d+c\). Lemma~\ref{lem:rec}, applied to the finitely many pairs \(i,\alpha\), gives a constant \(B\ge1\) with
\[
 \dim_k \{\pi f|_{S_N}: f\in\End_A(X_N)\}\le B.
\]
In contrast, \(\dim_k\pi S_N=(m'+1)\dim_K U\).

Decompose \(X_N\) into indecomposables and denote its summand projections by \(p_i\). The sum of \(\pi p_i|_{S_N}\) is \(\pi|_{S_N}\). A basis of their span uses at most \(B\) of them. Expressing the sum in this basis and using subadditivity of rank shows that one projection \(p\) has
\[
 \operatorname{rank}_k(\pi p|_{S_N})\ge (m'+1)\dim_K U/B .
\]
Take \(M=pX_N\), \(E=\End_A M\), \(Y=E p S_N\). A minimal set of \(E\)-generators of \(Y\) can be taken among \(p s\), \(s\in S_N\), by choosing a basis modulo \(JY\). For each such generator the space \(\pi E p s\) has dimension at most \(B\), by evaluating the bounded space of restricted maps at \(s\), extending \(E\) by zero on the complement. Consequently
\[
    \dim_D(Y/JY)\ge\frac{(m'+1)\dim_K U}{B^2},
    \qquad \dim_k M/Y\le\dim_k X_N/S_N .
\]
For the codimension bound, the projection induces a surjection \(X_N/S_N\to M/Y\). Taking \(B\) integral, choose \(N=D_0+B^2 m\). The dimension and codimension bounds give the stated constant after enlargement. Finally \(m\dim_k D\le\dim_k M\).
\end{proof}

\begin{corollary}[Size of the realizing modules]\label{cor:size}
The rank-\(m\) intervals over \(D\), containing the \(k\)-sublattices furnished by Theorem~\ref{thm:linear} and Lemma~\ref{lem:endo-layer-interval}, can be chosen so that all their points have free realizations on modules of dimension \(O_A(m^2)\). For \emph{any} copy of \(\mathcal L_k(m)\) as a sublattice of \(L_A\), every free realization of its upper endpoint has dimension at least \(m^2\). In the usual syntax of scalar homogeneous equations, the optimal orders of growth for both the number of variables (including quantified variables) and the number of equations are \(\Theta_A(m^2)\).
\end{corollary}
\begin{proof}
Put \(a=\dim_k A\) and \(n=\dim_k M\le C_A m\). For noninjective \(M\), take the almost split sequence starting at \(M\), with middle term \(B\) and last term \(\operatorname{Tr}(\Hom_k(M,k))\) \cite[Chapter~V]{ARS}. Here the transpose \(\operatorname{Tr}\) is the cokernel obtained by applying \(\Hom_{A^{\mathrm{op}}}(-,A)\) to the differential in a minimal projective presentation. In such a presentation of the right module \(\Hom_k(M,k)\), the first projective is a summand of \(A^n\) and the relation projective is a summand of \(A^{an}\) by lifting generators of the kernel. Dualizing the latter into \(A\) bounds the dimension of the transpose by \(a^2 n\). Thus \(\dim B\le(1+a^2)n\), also valid for the map to \(M/\soc M\) in the injective case. The lower endpoint is generated on \(B^m\); at most \(m\) lifts on \(M\) give any intermediate point. A module of dimension \(l\) with a mark is presented with \(l\) basis variables, the free variable for the mark, and at most \(al+1\) equations recording multiplication by a basis of \(A\) and the mark.

Conversely let \(B_0,T\) be the bounds of any embedded copy. In \(T/B_0\) the coordinate lines yield a direct sum of \(m\) nonzero isomorphic functors. Indeed the lattice operations hold pointwise and the diagonal in each coordinate plane gives a common complement to the axes, hence an isomorphism. Each functor is finitely generated as a quotient of a point of \(L_A\). Choose a simple quotient \(S_M\) of one of them. Such a quotient exists by finite generation, and a generator on an indecomposable \(M\) identifies it with the simple top of \(P_M\). We get \(T\twoheadrightarrow S_M^m\). Evaluating at \(M\) gives \(\dim_k M\ge m\dim_k D\ge m\). Any realization on \(N\) gives an epimorphism \(P_N\to S_M^m\). By Yoneda only summands isomorphic to \(M\) contribute, each with simple image at most. Hence \(N\) contains at least \(m\) copies of \(M\).

With \(v\) total variables and \(q\) equations the standard free realization has presentation \(A^q\to A^v\to N\to0\). Thus \(v\ge m^2/a\). Expand each relation vector in a \(k\)-basis of \(A\). The resulting \(aq\) vectors of \(k^v\) can be placed in at most \(aq\) coordinates by a scalar basis change. Consequently \(N\) is a direct sum of a free module and a module of dimension at most \(a^2q\). For \(m>a\) the forced indecomposable \(M\) has dimension greater than \(a\) and cannot be projective. Its copies must occur in the latter summand, giving \(q\ge m^2/a^2\). These counts do not measure the bit length of field coefficients.
\end{proof}

\subsection{A uniform nilpotence bound for the selected witnesses}

\begin{corollary}\label{cor:rad}
In Theorem~\ref{thm:linear} the witnesses may also be chosen with the nilpotence index of \(J\) bounded independently of \(m\). Consequently, for every field, some radical layer \(J^iM/J^{i+1}M\) of each selected module has \(D\)-dimension at least a fixed positive multiple of \(\dim_k M\).
\end{corollary}

\begin{proof}
Keep the selected \(M=pX_N\) and \(Y=E pS_N\) from the proof. Let \(c_0\) bound both \(\dim_k(X_N/S_N)\) and \(\dim_k(M/Y)\).
One can write \(Y\) as a sum of \(pS_N\) and at most \(c_0\) further translates \(g_i p S_N\) with \(g_i\in E\), by adding vectors spanning modulo \(pS_N\). Hence
\[
       \dim_k\{\pi f|_Y:f\in E\}\le B(c_0+1).
\]
Indeed restriction to all these translates is injective on this space of maps, and precomposition by each \(g_i p\) gives maps on \(S_N\) in the same bounded space as before. The displayed space is a right \(E\)-module by composition since \(Y\) is stable. Its filtration by powers of \(J\) reaches zero within \(B(c_0+1)\) steps by Nakayama. The same argument on \(M/Y\) gives \(J^{c_0}M\subseteq Y\). Thus for \(u=c_0+B(c_0+1)\) we have
\[
        J^uM\subseteq W_N:=W\cap X_N .
\]
If \(W=0\) this suffices.

Choose the adapted basis above starting with a \(k\)-basis of a constant model \(W=C_K\). Set \(J_C=\rad\End_A(C)\). Every \(A_K\)-map \(h:V\to C_K\) restricts on \(W\) to an element of \(K\otimes_k J_C\). Indeed, writing \(i:W\to V\) for inclusion, \(igh\) is a nonunit in \(Z\) for every \(g\in\End_{A_K} W\). Nilpotence of \(igh\) implies that of \(ghi\), giving the radical criterion. The equality of radicals here is for a purely transcendental extension.

Let \(C^\vee=\Hom_k(C,k)\). Under
\((C^\vee\otimes_A C)^*_{k}\cong\End_A C\) choose tensors spanning the annihilator of \(J_C\), where \(*_k\) denotes the \(k\)-dual. Their images in \(C^\vee\otimes_A V\) vanish, since every \(K\)-linear functional on that space corresponds to a map \(h\) as above. Clearing denominators and passing to a finite stage as in the proof of Theorem~\ref{thm:linear}, we obtain \(q_1(t)\ne0\) and \(D_1\ge\deg q_1\) such that, for \(0\le j\le N-D_1\), every map \(X_N\to C\) restricts along
\[
             C\to X_N,\qquad c\mapsto q_1(t)t^j c
\]
to an element of \(J_C\). More explicitly, the tensors become zero after multiplying their second component by \(q_1\) in \(C^\vee\otimes_A X_{D_1}\). Transport by \(t^j\) and evaluation on a map to \(C\) yield the assertion.

Those copies of \(C\) form a direct summand \(C^{a_N}\) of \(W_N\), where \(a_N=N-D_1+1\), by projecting the coefficient field \(K\) as a \(k\)-space onto the span of the indicated polynomials. The complement \(H_N\) has bounded dimension, say \(\le H_0\), by the degree estimate on \(bX_N\) restricted to the first \(\dim_k C\) coordinates. We take \(N\ge D_1\) throughout, enlarging the witness constant if necessary.

Extend the operators in \(J^u\) by zero on the chosen complement of \(M\) in \(X_N\) and restrict to \(W_N\). Their image \(\mathcal R\) is a nilpotent algebra, initially with a bound depending on \(N\). Each entry of its \(C^{a_N}\)-to-\(C^{a_N}\) block lies in \(J_C\), since each operator maps all of \(X_N\) into \(W_N\) and can then be projected to any \(C\) coordinate. Put
\[
 V_i=(J_C^i C)^{a_N}\oplus 0,\qquad T_i=V_i+\mathcal R V_i.
\]
These \(T_i\) are stable and decreasing. Since \(\mathcal R T_i=\mathcal R V_i\subseteq V_{i+1}+H_N\), the image of \(\mathcal R T_i\) modulo \(T_{i+1}\) has dimension at most \(H_0\). A nilpotent algebra acting on a space of dimension \(h\) kills it in at most \(h\) steps, by strict decrease of the nonzero images. Thus \(\mathcal R^{H_0+1}T_i\subseteq T_{i+1}\) and \(\mathcal R^{H_0}W_N\subseteq T_0\). If \(J_C^\ell=0\) this gives
\[
       \mathcal R^{H_0+(H_0+1)\ell}W_N=0,\qquad
       J^{\,u(1+H_0+(H_0+1)\ell)} M=0 .
\]
The action of \(E\) on \(M\) is faithful. The final layer estimate follows by summing dimensions, using the bound on \(\dim_k D\) in Theorem~\ref{thm:linear}.
\end{proof}

This bound concerns a selected family of indecomposables. For comparison, \cite[Theorem~1.1]{TangLoewy} concerns bounds on the endomorphism Loewy lengths of \emph{all} finite indecomposables. We use no result from that paper.

\section{Transfer and proof of the classification}

\begin{lemma}\label{lem:universal-transfer}
Suppose \(L_A\) contains copies of \(\mathcal L_k(m)\) as sublattices
for arbitrarily large \(m\). The universal theory of \(L_A\) in the
constant-free lattice language is the common universal theory of the
\(\mathcal L_k(m)\), \(m\geq1\). This common theory depends only on
the characteristic of \(k\).
\end{lemma}

\begin{proof}
Every finite-dimensional subspace lattice over \(k\) occurs, by
taking subspaces of a larger space. Conversely, suppose a finite
conjunction of lattice equations and inequations holds at a tuple
in \(L_A\). Each inequation is witnessed on some finite-dimensional
module, by the functor description. On the direct sum of the
finitely many witnesses all inequations hold simultaneously and
all equations are preserved. If necessary include the regular
module to ensure positive dimension. Evaluation thus gives a
solution in a single \(\mathcal L_k(m)\). Applying this to each
disjunct of an existential sentence proves the universal assertion.

For the field comparison we adapt the argument of
\href{https://www2.mathematik.tu-darmstadt.de/~herrmann/sat8.pdf}{Herrmann,
Tsukamoto and Ziegler, Fact~3}. Let \(k_0\) be the prime subfield.
Extension of scalars supplies one
direction for the comparison with \(k_0\). For the converse, pass
from \(k\) to its algebraic closure. In fixed dimension the existence
of a solution to a given finite diagram of equations and inequations
is a field sentence without parameters. Subspaces are coded by
spanning tuples, membership by linear combinations, and sum and
intersection by their membership conditions. Completeness of the
theory of algebraically closed fields in fixed characteristic
gives a solution over \(\overline{k_0}\). The finitely many spanning
vectors have coordinates in a finite extension of \(k_0\), and
scalar extension reflects equalities and inequalities of subspaces.
Restricting these finite-dimensional spaces to \(k_0\) preserves
sums and intersections and multiplies dimension by the extension
degree. This proves the last assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:finite-type}]
For infinite representation type, apply Theorem~\ref{thm:linear} in Lemma~\ref{lem:endo-layer-interval}. When \(A_{k^{\mathrm{sep}}}\) is split, Corollary~\ref{cor:short} suffices. The universal-theory assertion
now follows from Lemma~\ref{lem:universal-transfer}.

The undecidability step belongs to the classical word problem for
projective geometries, going back to
\href{https://www.jstor.org/stable/1996907}{Lipshitz} \cite{Lip}. See also the
\href{https://www2.mathematik.tu-darmstadt.de/~herrmann/qex38.pdf}{discussion
by Herrmann, Tsukamoto and Ziegler, p.~2}. We record the reduction
to specify its logical form. The group reduction by graphs in three
complementary summands uses
only lattice equations together with one inequation. Explicitly,
in a variable interval \([l,h]\) write its direct-sum and
common-complement conditions using meet, join and the relative
bounds \(l,h\). Constrain all variables to the interval by equations.
In a subspace lattice the interval is the subspace lattice of \(h/l\).
The equations on word graphs express the relators. If \(u\) is the
identity graph and \(g_j\) are the generator graphs, impose
\[
                  u\wedge g_1\wedge\cdots\wedge g_s\ne u .
\]
Among graphs of isomorphisms inclusion forces equality, so this
expresses nontriviality and rules out a collapsed interval. These
conditions have a solution in some finite-dimensional space over
\(k\) exactly when the input group admits a nontrivial finite
quotient, by the regular action in one direction and residual
finiteness of finitely generated linear groups in the other. The
negation is a universal Horn sentence, proving undecidability.
Replacing the value of each binary operation by a new existential
variable and asserting the corresponding least-upper-bound or
greatest-lower-bound property with a universal quantifier gives
undecidability already for the \(\exists\forall\) fragment of
the pure order.

We recall the short vector-space test for identities, a special
case of the submodule identity problem of
\href{https://doi.org/10.1007/BF02485400}{Hutchinson and Cz\'edli} \cite{HC}.
To test \(s\leq t\), attach a formal vector to every node of the
term tree of \(s\), over the prime field. Take the vector space on
these symbols modulo the following relations. At a join the parent
equals the sum of the children, and at a meet it equals each child.
Assign to a variable the span of the images of its own leaves,
or zero for an absent variable. The root belongs to \(s\).
Its membership in \(t\) is a finite linear calculation. If membership
holds, any vector in an arbitrary evaluation of \(s\) can be lifted
by choosing decompositions at joins and copying at meets. This
defines a linear map out of the formal space carrying each variable
into its assigned subspace in the evaluation, hence carrying \(t\)
into the corresponding value of \(t\). If membership fails, the
formal space witnesses failure. Testing both inclusions decides
identities.

For \(h\)-distributivity use Proposition~\ref{prop:exact-h}.
If \(A\) is representation-finite, evaluation on representatives
\(M_1,\ldots,M_s\) of the indecomposables embeds \(L_A\) into the
product of the subspace lattices of their underlying spaces. Take
\(h=\max_i\dim_k M_i\). In infinite type the sublattices just
constructed give failure for every \(h\).

Finally, in finite type over a finite field the product is finite.
For an algebraically closed field we give a parameter argument.
A subfunctor is specified by subspaces \(H_i\subseteq M_i\) subject to
\(fH_i\subseteq H_j\) for a fixed basis of each
\(\operatorname{Hom}_A(M_i,M_j)\). These conditions suffice by
additivity and matrix decomposition of morphisms. Every such
subfunctor is finitely generated by bases of the \(H_i\).
This interprets the order in \(k\) with a fixed finite tuple
of parameters. For any such tuple its ideal of polynomial relations
over the prime field has a finite generating set. Hardwiring that
set, quantifier elimination for algebraically closed fields and ideal
membership decide its theory. This proves the stated nonuniform
claim.
\end{proof}

\begin{remark}
For each fixed positive number \(a\) of free variables the same
conclusions hold for \(\mathrm{pp}^a_A\). The first coordinate, with
the others zero, embeds \(L_A\) as a sublattice. Evaluation now uses
\(M^a\), and the finite-type argument uses the finitely many \(M_i^a\).
The number of variables in the lattice sentences is unrestricted.
\end{remark}

\begin{remark}
The field qualification on the decidability assertion matters.
Over \(A=M_3(\mathbb Q)\) there is just one simple module up to
isomorphism, of rational dimension three, and every module of
finite dimension is semisimple. Its simple has only scalar
endomorphisms, giving \(L_A\simeq\mathcal L_{\mathbb Q}(3)\).
The atoms and coatoms recover the projective plane over
\(\mathbb Q\). A projective frame gives affine axes, origin and
unit points. Parallels transfer a coordinate from one axis to the
other. From \((a,b)\) the line of slope \(-1\) meets the horizontal
axis at \(a+b\). The parallel through \((a,0)\) to the line from
\((1,0)\) to \((0,b)\) meets the vertical axis at \(ab\). These
are incidence constructions, and all frames give isomorphic
fields. Quantifying the frame transfers the undecidability of the
rational field by
\href{https://doi.org/10.2307/2266510}{Julia Robinson's theorem}
to this representation-finite example.
\end{remark}

\begin{corollary}\label{cor:minimal-size}
Eight is the least cardinality of a finite unital ring whose
one-variable pp lattice has undecidable first-order theory.
This minimum is attained by a commutative algebra whose common
theory of modules is decidable.
\end{corollary}

\begin{proof}
Take \(R=\mathbb F_2[x,y]/(x,y)^2\). The representations \(T_n\)
above, defined over \(\mathbb F_2\), give \(R\)-modules by letting
\(x,y\) act from the source to the target by the two arrows and
kill the target. Since the images span the target, endomorphisms
preserve it. Their two diagonal blocks are a common scalar and the
block from source to target is arbitrary. Thus the endomorphism
ring is local and the modules are indecomposable of unbounded
dimension. The target is annihilated by the endomorphism radical,
so Lemma~\ref{lem:endo-layer-interval} gives the intervals directly,
independently of the general embedding theorem.

Decidability of the common theory of \(R\)-modules follows directly
from \cite[Proposition~5.3]{PT}, since the radical is generated by
\(x,y\) and has square zero. For clarity the reduction in this case
also follows from decidability for the Kronecker algebra over the
finite field \(\mathbb F_2\) \cite[Section~7]{PT}.
A Kronecker representation \((V,W;a,b)\)
defines an \(R\)-module \(V\oplus W\) by the same construction.
This is an effective interpretation, using the vertex idempotents
to select \(V,W\). Every \(R\)-module of any cardinality is
isomorphic to one of these. Indeed take \(W=xM+yM\), which is
killed by both operators, and choose a vector-space complement
\(V\) of \(W\). This choice proves surjectivity on isomorphism
classes and need not be definable. Translating sentences therefore
decides the common theory of \(R\)-modules.

Below order eight the additive group of a nonzero finite ring is
cyclic unless it is \(C_2^2\). In the cyclic case the identity has
order the exponent of the additive group, hence generates it, so
the ring is \(\mathbb Z/m\mathbb Z\). Its finite modules have only
finitely many indecomposable types by the classification of finite
abelian groups. In the remaining case the ring has basis \(1,t\)
over \(\mathbb F_2\), hence is a quotient by a monic quadratic, giving
a field, a product of fields, or the dual numbers. Each again has
finite representation type. In all cases evaluation on finite
indecomposables makes the lattice finite.
\end{proof}

\section{The Horn reduction in subspace lattices}\label{sec:frame}
Here are details of the transfer used in Theorem~\ref{thm:finite-type}. Throughout, the meet and join are the subspace operations and variable endpoints are constrained by \(l\le h\). Given a finite presentation of a group \(G\), take three summands \(A_1,A_2,A_3\) in a variable interval \([l,h]\). We reason in the quotient \(h/l\), writing \(0,1\) for its endpoints. Require
\[
 A_1\wedge A_2=0,\quad (A_1\vee A_2)\wedge A_3=0,\quad
 A_1\vee A_2\vee A_3=1 .
\]
In \(A_i\vee A_j\) the common complements of the two blocks are precisely the signed graphs \(G_{ij}(f)=\{x-f(x):x\in A_i\}\) of isomorphisms \(f:A_i\to A_j\), by the two coordinate projections. Reversing indices takes inverses. For three distinct indices cancellation of the middle coordinate gives the frame identity
\[
 G_{ik}(gf)=(G_{ij}(f)\vee G_{jk}(g))\wedge(A_i\vee A_k).
\]
This is the graph construction in modular lattice theory, cf.~\cite{HTZ}. Fix graphs of \(u:A_1\to A_2\) and \(v:A_2\to A_3\). Graphs from the first block to the second represent \(\operatorname{GL}(A_1)\) by \(f\mapsto u^{-1}f\). To form the product represented by \(gu^{-1}f\), form \(vg\), then \((vg)u^{-1}\), then \(((vg)u^{-1})f\), and postcompose by \(v^{-1}\). The three indices in each calculation are distinct. Use variables for inverse generators with both product equations. The presentation is thereby expressed by equations. The single inequation in the proof of Theorem~\ref{thm:finite-type} excludes the trivial image.

A nontrivial finite quotient gives such an assignment by its regular permutation representation over \(k\), with three copies of the representation space. Conversely any assignment yields a nontrivial finitely generated linear image. It has a nontrivial finite quotient by Mal'cev's theorem. Indeed reduce the ring generated by the matrix entries of generators and inverses modulo a maximal ideal after inverting a nonzero entry of a difference from the identity. Fields finitely generated as rings are finite. This proves the equivalence needed for the reduction from \cite[Theorem A]{BW}, including positive characteristic.

\begin{corollary}[Detecting the characteristic]
For algebras of infinite type the universal Horn theories of the unary lattices agree exactly when the characteristics agree.
\end{corollary}
\begin{proof}
The forward distinction can be tested in finite-dimensional geometries by the transfer lemma. In the preceding frame put \(w=vu\) and allow signed graphs \(H(f)=G_{12}(f)\) of arbitrary linear maps. Starting at \(H(0)=A_1\), the operation
\[
 T=(H(f)\vee A_3)\wedge (G_{13}(w)\vee A_2),\qquad
 H(f+u)=(T\vee G_{32}(v^{-1}))\wedge(A_1\vee A_2)
\]
adds \(u\), since the vectors of \(T\) are \((x,-f(x),-w(x))\).
For a prime \(p\), require the \(p\)-th iterate to equal \(A_1\) and \(A_1\ne l\). This finite list of equations and one inequation is solvable exactly in characteristic \(p\). Its negation is a universal Horn sentence. The reverse implication follows from the characteristic transfer.
\end{proof}

\begin{corollary}[One universal variable]
Let \(A\) have infinite representation type over any field. The existential theory of the order of \(L_A\) is decidable. Its \(\exists^*\forall^1\) theory is undecidable.
\end{corollary}
\begin{proof}
Every finite poset embeds in a Boolean order by taking principal downsets. Coordinate subspaces realize that Boolean order inside the sublattices of Theorem~\ref{thm:finite-type}. Thus every possible finite order pattern is realized and enumerating the orders and assignments on at most the number of variables decides the existential fragment. For the second assertion use the graph equations above with existentially named intermediate values. The assertions defining the meet and join of two variables are universal in the order, and each of these assertions needs only one universally quantified competitor. All conjuncts can reuse that competitor by pulling the universal quantifier in front of their conjunction. This bound concerns the syntax of sentences about the order, independently of the arity of its pp formulas.
\end{proof}

\section{Uniformity in fixed algebra dimension}\label{sec:uniform}

\begin{theorem}\label{thm:uniform}
There are total recursive functions \(b(a)\) and \(C(a)\), for \(a\ge1\), valid simultaneously over all fields for algebras \(A\) of dimension \(a\).
\begin{enumerate}
\item In finite type the number and dimensions of finite indecomposables are bounded by \(b(a)\). Consequently the single identity \(\mathrm D_{b(a)}\) in the unary lattice characterizes finite type in dimension \(a\).
\item In infinite type one can take \(C_A=C(a)\) in Theorem~\ref{thm:linear} and bound the radical nilpotence index in Corollary~\ref{cor:rad} by \(C(a)\) for the same witnesses. In particular the constants in the upper quadratic bounds of Corollary~\ref{cor:size} can be made uniform in \(a\).
\end{enumerate}
The proof for arbitrary fields uses the input of Proposition~\ref{prop:source}. Restricting to algebras with separable semisimple quotient gives both conclusions with their own recursive bounds from the split case alone.
\end{theorem}

The first bound on indecomposables is \cite[Theorem~10.1(i)]{Hexagon}. We supply the proof with a smaller finite test and include the finite data needed to control the growth and nilpotence assertions. The uniformity method is related to the bounded-degree transfers in \cite[Chapter~4]{Sch}. All first-order tests below are in the field, with the multiplication table and unit of \(A\) named.

\begin{proof}
\emph{Finite type.} For \(g\ge1\) ask for a module \(G\) of dimension \(g\) such that every module of dimension at most
\[
                  D_g=a+(a-1)g^2
\]
is a summand of \(G^{D_g}\). This is a finite list of matrix conditions at each \(g\). A basic additive generator passes the test by Krull--Schmidt. Conversely suppose \(U\) is of least dimension outside \(\operatorname{add}G\). It is indecomposable. Choose a simple quotient \(U\to S\) with kernel \(\bigoplus_i X_i^{m_i}\), where the \(X_i\) are distinct indecomposable summands of \(G\). Lift a cyclic epimorphism \(A\to S\) to \(A\to U\), and let \(I\) be the kernel of \(A\to S\). Then \(U\) is the quotient of \(\ker(U\to S)\oplus A\) by \(\{(-h(i),i): i\in I\}\), where \(h:I\to\ker(U\to S)\) is the restriction of the lift. For each \(i\) its \(m_i\) components in \(\Hom_A(I,X_i)\) are linearly independent over \(k\). A scalar basis change killing one component would split off \(X_i\) in \(U\), leaving a nonzero quotient mapping onto \(S\). Therefore
\[
 \dim_k U\le a+(a-1)\sum_i(\dim_k X_i)^2\le D_g,
\]
contrary to the test.

\emph{Finite data for the infinite case.} We describe a family of tests with integer size parameters. At each size the following conditions are first-order.
Choose \(V=k(t)^r\) with rational action matrices, their common denominator \(b\), and a bound \(c\ge0\) on the degrees after clearing \(b\). Require that its first \(w<r\) coordinates form a constant submodule \(W=C_{k(t)}\) with the indicated constant basis. Write \(\pi\) for projection onto the remaining coordinates. Use \(X_N\) of Section~\ref{sec:moving} for these data. Choose \(0\ne q\in k[t]\), an integer \(D_0\ge d+\deg q\) and \(P=\sum_{j=0}^d P_j(x)y^j\in k[x,y]\) with \(d=\deg_y P=\deg_x P>0\), \(P_d\ne0\), each irreducible factor having equal positive degrees in the two variables. Require
\[
  \sum_{j=0}^d P_j(t)\,\pi h\big(q(t)t^j e_i\big)=0
 \quad(1\le i\le r,\ h\in\Hom_A(X_{D_0},V)).
 \tag{R}\label{eq:certR}
\]
For \(w>0\) require also \(0\ne q_1\in k[t]\) and \(D_1\ge\deg q_1\) such that
\[
    c'\longmapsto f(q_1(t)c')\ \in\rad\End_A C
       \qquad\text{for every } f:X_{D_1}\longrightarrow C
       \text{ in }A\text{-}\mathrm{mod}.
 \tag{J2}\label{eq:certJ}
\]
For \(w=0\) use \(D_1=0\).

Here \(r,w,c,D_0,D_1,d\) and all degree bounds are part of the size. Multiplying by \(b\) realizes \(X_D\) in a finite coefficient space of dimension \(r(D+c+1)\), so bases and action tables can be determined by minors. For \eqref{eq:certR}, the matrix entries of \(h\) solve a homogeneous system over \(k(t)\) in \(r\dim_k X_{D_0}\) unknowns. Each required row must belong to the row span of that system. Rank tests after clearing denominators reduce this to polynomial coefficient conditions over \(k\), with no quantification over functions of unbounded degree. Condition \eqref{eq:certJ} is a finite matrix test using \(u\in\rad E\) if and only if \(1-vu\) is invertible for every \(v\in E\). Irreducibility of the factors in a specified factorization is tested by excluding all factorizations of bounded bidegree. Thus the whole list is effective.

Every infinite-type algebra has such data. In Section~\ref{sec:moving} the zero tensors at stage \(D_0\), paired with \(h\), give \eqref{eq:certR}. The annihilator of \(H\) has positive mixed degree since the induced identity on \(U\ne0\) is nonzero. The zero tensors at stage \(D_1\) give \eqref{eq:certJ}. Conversely these two finite conditions suffice for the truncation proofs. Precomposing with multiplication by \(t^j:X_{D_i}\to X_N\), \(j\le N-D_i\), gives all required translates. Neither minimality of \(V\) nor generic nonisomorphism is needed once these conditions hold.

For clarity, a bound in Lemma~\ref{lem:rec} at bidegree \((d,d)\) and degree allowance \(C'\) is \(d(C'+3d+1)\). For an irreducible factor of degree \(e\) use \(g=1+x^{C'+2e+1}Q_e(x)\) in that proof. After previous factors of total degree \(f\), replace \(C'\) by \(C'+2f\) and use \(2f+3e\le3d\). A remaining sequence of length at most the remaining degree is bounded directly by its number of coefficients. Consequently we may use
\[
 \begin{aligned}
 B&=r^2d(D_0+c+2d+1),&
 N&=D_0+D_1+B^2m,\\
 c_0&=r(c+D_0-d),&
 H_0&=w(c+D_1).
 \end{aligned}
\]
Indeed \(\dim_k X_N\le r(N+c+1)\), and the \(r(N-D_0+d+1)\) vectors spanning \(S_N\) are independent. Similarly \(\dim_k W_N\le w(N+c+1)\). The proof of Corollary~\ref{cor:rad} now applies with \(\ell=\max(1,w^2)\) since \(\dim_k\End_A C\le w^2\). With \(u=c_0+B(c_0+1)\), one common bound for the dimension multiplier, codimension and radical index is
\[
 \max\{1,\ r(D_0+D_1+B^2+c+1),\ c_0,\ u(1+H_0+(H_0+1)\ell)\}.
\]
For \(w=0\) the smaller radical bound \(u\) suffices. Each successful test forces unbounded width, excluding finite type.

\emph{Uniformity.} If no finite list of sizes sufficed, take algebras passing none of the first \(n\) tests in an enumeration of both families, and take a nonprincipal ultraproduct of their fields and structure constants. The dimension remains \(a\). By \L o\'s' theorem the resulting algebra passes no test, a contradiction. To obtain recursive bounds, enumerate formal first-order proofs from the field and algebra axioms until a disjunction of an initial segment of the tests is proved. Completeness guarantees termination. Take the maxima of the bounds for the successful list of sizes, including \(1\). Proposition~\ref{prop:exact-h} and Theorem~\ref{thm:finite-type} give the identity assertion. The search gives no practical estimate for its running time.

For the restricted assertion add the first-order requirement that the semisimple quotient be separable. Its radical is defined by the unit test just used, and separability of the quotient \(B'\) is the existence of a \(B'\)-bimodule splitting of \(B'\otimes_k B'\to B'\). In this class the split branch of Proposition~\ref{prop:source} supplies all the required witnesses. The rest of the proof is unchanged.
\end{proof}

\section{Scope}
Theorem~\ref{thm:jets} trades the existence of a fixed-dimensional family for control of repetitions at smaller truncation lengths. Proposition~\ref{prop:inc} trades the finiteness problem, under finiteness in each dimension, for the uniform inequality~\eqref{eq:uniforminc}. Neither reformulation supplies the missing uniform assertion for arbitrary nonsplit algebras. The general use of \cite[Theorem~1.4]{Tang} in Proposition~\ref{prop:source} remains.

The elementary proof for the eight-element example, the interval lemma and the optimal distributivity formula use neither a moving family nor an embedding theorem. The general-field argument for the linear bound controls an endomorphism submodule of bounded codimension. Corollary~\ref{cor:rad} also establishes uniform radical nilpotence for this family in arbitrary characteristic. Even over a perfect field one cannot replace the submodule generator condition in the proof by unbounded endolength alone.

The universal comparison uses the signature without designated least and greatest elements. The embedded intervals generally have their own endpoints. Neither the full elementary theory of an infinite-type lattice nor its universal theory with named bounds is computed by the transfer statement.
\subsection*{Provenance}
OpenAI ChatGPT and Codex assisted with the mathematical arguments, literature searches, counterexample tests, programming and revision. The manuscript was drafted primarily with these tools. The author followed parts of the proofs. The general infinite-type argument uses Tang's finite-length criterion. The paper identifies this dependency explicitly.

\end{document}